\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[unicode,breaklinks,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{mainthm}{Theorem}

\usetikzlibrary{decorations.pathreplacing}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposal}[theorem]{Proposed result}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\author{Mingchang Liu}
\date{}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\ }
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\SL}{SL}
\title[Maps and rank defects in the Foulkes problem]{Maps and rank defects in the Foulkes problem}
\hypersetup{bookmarksdepth=2,pdftitle={Maps and rank defects in the Foulkes problem},pdfauthor={Mingchang Liu}}
\begin{document}
\begin{abstract}
Let $1\le a\le b$ and $\lambda\vdash ab$. We compare the multiplicities of $s_\lambda$ in
$h_a[h_b]$ and $h_b[h_a]$ using three maps on highest weight spaces. For
$b=a+1$, $\ell(\lambda)\le a$ and $\lambda_2\le a+1$,
deletion of a centered variable is onto except in two families.
In both families the multiplicities agree and deletion misses one
dimension. An exact computation exhibits a sparse transfer
that loses rank even when the target multiplicity is larger. We prove that the Foulkes--Howe map is
injective when $\lambda_3\le2$ and $\lambda_4\le1$, and prove
the multiplicity inequality whenever at most four boxes lie
below the first two rows.
\end{abstract}
\maketitle
\section{Introduction}
For $(22,6,2)$ at degrees five and six, deleting a centered variable
gives a map of rank five between two six-dimensional highest weight
spaces. Increase the second degree to seven and keep the last two
rows fixed. For the resulting partition $(27,6,2)$, deleting two
variables maps a seven-dimensional space onto a six-dimensional one.
What restores the missing dimension?

For $1\le a\le b$ and
$\lambda\vdash ab$, write
\[
 S=[s_\lambda]h_a[h_b],\qquad T=[s_\lambda]h_b[h_a].
\]
These are the multiplicities of $\mathbf S_\lambda V$ in
$\Sym^a(\Sym^b V)$ and $\Sym^b(\Sym^a V)$, respectively, over $\C$ with
$\dim V\ge\ell(\lambda)$. We use the usual notation for Schur functions,
complete symmetric functions and plethysm \cite{Mac}. Foulkes
\cite{Foulkes} conjectured that $S\le T$. We take missing parts of a partition to be zero.

There are three maps in this paper. The first sets a variable equal
to zero, the second redistributes one letter from each variable to
a new one, and the third restricts a polynomial to products of
linear forms. They answer different questions even on the same
partition. For the first map we begin with a range in which the
inequality itself is known in several forms.

\begin{mainthm}\label{thm:row}
If $\lambda_2\le a+1$, then $S\le T$.
\end{mainthm}

Even at $b=a+1$ this includes diagrams with nearly all their boxes
below the first row. For example $((a+1)^a)$ has $a^2-1$ such boxes.
When $\ell(\lambda)>a$ the source vanishes. Otherwise we reduce
every pair $a<b$ to this adjacent pair, keeping
the diagram below the first row. There the two sides count symmetric
polynomials on $a$ and $a+1$ vector variables. Adding a variable gives
room for more polynomials. The difficulty is that the degree allowed
in each variable drops by one.

For $b=n=a+1$ and $\ell(\lambda)\le a$ put
$\beta=(\lambda_2,\lambda_3,\ldots)$, the diagram below the first row.
Write a highest weight vector as a polynomial in vector
variables, which we call slots. Set the first coordinate of each
slot to one and subtract the mean from the remaining coordinates.
Let $M_d(\beta)$ denote the symmetric highest weight polynomials
of type $\beta$ on $d$ centered slots. In $M_{d,c}(\beta)$ we
require degree at most $c$ in each slot after subtracting the mean.
The two multiplicities $S,T$ are the dimensions of $M_a(\beta)$
and $M_{n,a}(\beta)$ respectively, since the degree bound $n$
is automatic for $\beta_1\le n$. Deletion goes from the second
space to the first by setting the last slot to zero.
To lift a polynomial in the
smaller number of variables we prescribe the constant coefficient in
the last variable and kill the term of degree $n$. The two requirements
can interfere.

\begin{mainthm}\label{thm:rank}
Let $b=n=a+1$ and $\lambda=(an-|\beta|,\beta)\vdash an$,
with $\ell(\lambda)\le a$ and $\beta_1\le n$. Then
centered deletion $M_{n,a}(\beta)\to M_a(\beta)$ is onto except for
\[
  \beta=(n,2),\quad n\ge4,\qquad\text{and}\qquad
  \beta=(n^{a-2},n-2),\quad n\ge6\ \text{even}.
\]
In both families $S=T$ and the rank is $S-1$.
\end{mainthm}

Already at $(a,n)=(3,4)$, deletion is zero between the two
one-dimensional spaces for $\lambda=(6,4,2)$, by
\eqref{eq:center-witness}. Figure~\ref{fig:defects} relates the two families.
Section~\ref{sec:center} proves Theorems~\ref{thm:row}
and~\ref{thm:rank}. For the first exceptional tail we shall compute the
difference $T-S$ at every larger gap in Section~\ref{sec:return}.
The sparse transfer of Table~\ref{tab:five} goes in the opposite direction.
It moves one letter from each old slot to a new one.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.6mm,y=-3.6mm,line width=.4pt,
 every node/.style={font=\small}]
\fill[black!30] (0,0) rectangle (6,1) (0,1) rectangle (2,2);
\foreach \r in {0,...,4} \foreach \c in {1,...,6}
  \draw[black!45] (\c,\r) rectangle ++(-1,1);
\draw[line width=.7pt] (0,0) rectangle (6,5);
\draw[decorate,decoration={brace,amplitude=3pt}]
  (0,-.3) -- node[above=4pt,font=\scriptsize]{$n=6$} (6,-.3);
\draw[decorate,decoration={brace,amplitude=3pt,mirror}]
  (-.3,0) -- node[left=4pt,font=\scriptsize]{$a=5$} (-.3,5);
\node[below,align=center] at (3,5.2)
  {$\beta=(6,2)$\\ $\lambda=(22,6,2)$};
\begin{scope}[xshift=62mm]
\fill[black!30] (0,0) rectangle (6,3) (0,3) rectangle (4,4);
\foreach \r in {0,...,4} \foreach \c in {1,...,6}
  \draw[black!45] (\c,\r) rectangle ++(-1,1);
\draw[line width=.7pt] (0,0) rectangle (6,5);
\node[below,align=center] at (3,5.2)
  {$\beta=(6,6,6,4)$\\ $\lambda=(8,6,6,6,4)$};
\end{scope}
\draw[<->] (7,2.5) -- node[above,align=center,font=\footnotesize]
  {complement,\\ rotate $180^\circ$} (16.2,2.5);
\end{tikzpicture}
\caption{The exceptional tails in Theorem~\ref{thm:rank} at $(a,n)=(5,6)$.
Rotating the white cells in either $a\times n$ rectangle through
$180^\circ$ gives the shaded tail in the other. Deletion has rank
$S-1$, namely five on the left and zero on the right.}\label{fig:defects}
\end{figure}
\begin{table}[ht]
\caption{Multiplicities and ranks on highest vectors at $(5,6)$.
Deletion goes from $T$ to $S$ and the sparse transfer from
$S$ to $T$, with the letters denoting dimensions. See
Appendix~\ref{app:rank}.}\label{tab:five}
\centering
\begin{tabular}{@{}lrrl@{}}
\toprule
$\lambda$ & $S$ & $T$ & Map and rank\\
\midrule
$(12,6,6,6)$ & 3 & 4 & deletion, $3$\\
$(10,8,6,4,2)$ &3 &14 & sparse transfer, $3$\\
$(22,6,2)$ &6 &6 & deletion, $5$\\
$(8,6,6,6,4)$ &1 &1 & deletion, $0$ and sparse transfer, $1$\\
$(12,12,6)$ &5 &6 & sparse transfer, $4$\\
\bottomrule
\end{tabular}
\end{table}

Realize the source for $b=a+1$ as
symmetric polynomials in vector slots $x_1,\dots,x_a$, homogeneous
of degree $a+1$ in each. Write $x_u$ for a new slot and define the sparse transfer by
\[
 E_{p,q}=\sum_j x_{jp}\frac{\partial}{\partial x_{jq}},
 \qquad \mathcal T=\Av_{a+1}\prod_{i=1}^a E_{u,i},
\]
where $\Av_{a+1}$ averages over all permutations of the $a+1$ slots.
The result has degree $a$ in each slot. The map commutes with $\GL(V)$.

\begin{mainthm}[{\cite[Sections~8--9]{Lift}}]\label{thm:col}
Let $b=a+1$. If $\lambda_a\ge2$, then $\mathcal T$ is injective
on the $\lambda$-isotypic component of the source. In particular $S\le T$.
\end{mainthm}

We give another proof in Section~\ref{sec:columns}. Two complete columns
supply the square of a determinant. Replacing one column in one copy
by the new slot
recovers the part missed by the first adjoint calculation.
The last line of Table~\ref{tab:five} shows that the choice of transfer matters. At $(5,6)$ the
Foulkes--Howe map is injective \cite[Theorem~6(a)]{CIM}. The sparse
transfer has a kernel on a three-row component.

\subsection{Restriction to products of linear forms}
The canonical Foulkes--Howe map goes from the space with
multiplicity $S$ to that with multiplicity $T$. Evaluate a polynomial
of degree $a$ on forms of degree $b$ at a product of $b$ linear
forms. The result is symmetric in the factors and has degree $a$
in each one. How much of the polynomial does this restriction
remember?

\begin{mainthm}\label{bd:hook}
Let $b\ge a\ge2$. The canonical map is injective on the
$\lambda$-isotypic component if $\lambda_3\le2$ and $\lambda_4\le1$.
If the tail $\tau=(\lambda_3,\lambda_4,\ldots)$ is a column (possibly empty), the map is an
isomorphism on this component.
\end{mainthm}

Section~\ref{bd:section} proves Theorem~\ref{bd:hook}.
When $\tau=(2,1^r)$, a collision of two binary roots allows us
to recover the coefficient of a quadratic term. The remaining
$r$ boxes contribute an exterior power. Its restriction introduces
an extra projective factor in the Wronskian argument.
The character difference in \cite{HookDrafts} thus describes
a cokernel. We give the formula, including the endpoint $r=a-2$,
in \eqref{bd:hookformula}.
At adjacent degrees and for the same tail, Theorem~\ref{rk:hooks} gives the kernel of deletion.

If at most four boxes lie below the first two rows, then $S\le T$
(Theorem~\ref{bd:four}). The adjacent cases $\tau=(3,1)$ and
$\tau=(4)$ require a direct comparison of multiplicities.
For the ordinary inequalities with $\tau=(3),(4)$ at all gaps
and with $\lambda_3\le2$ at adjacency see the drafts
\cite{ThreeRows,Adjacent}. At equal degrees the inequality is automatic. Theorem~\ref{rk:square}
studies the rank of the canonical map in this case.
At $(5,5)$ M\"uller and Neunh\"offer \cite{MN} found a nonzero kernel.
All eight types in its decomposition \cite[Theorem~6(b)]{CIM}
have $\lambda_4\ge2$. For example $(14,7,2,2)$ lies just outside
Theorem~\ref{bd:hook}.

\subsection{Related work}
Peng's asymptotic comparison \cite{Peng} allows the threshold to depend
on the dimension. The strict inequalities of \cite{Liu} concern diagrams
with many equal longest rows. Here the height may grow with $a$ and we
impose no lower bound on $\lambda_1$ beyond the partition condition.

The public repository \texttt{Vandamnson/foulkes-research-results}
contains several drafts without a named author. The notes \cite{Width}
give propagation in $b$ and a character formula at $\lambda_2=a+1$.
For stability in the inner degree see also the proof of
\cite[Theorem~6.4]{Sarkar}. At this width \cite{Missing,Height} use
centered polynomials to give sufficient conditions on other rows or
column heights. The draft \cite{Missing} also treats $\lambda_2=a+2$,
$\lambda_3\le a$. Its Section~2 mentions an earlier draft on
$\lambda_2=a+1$ that we have been unable to identify.
We make no priority claim for the inequality in Theorem~\ref{thm:row}.
Theorem~\ref{thm:rank} determines the precise rank of deletion.

For $(\lambda_2,\lambda_3)=(a+1,2)$ in Proposition~\ref{prop:deletion},
equality of multiplicities also follows from the calculation in
\cite[proof of Corollary~4.8]{DIP}. In our notation their formula for the
difference is the coefficient of $q^r$ in
$(q^a-q^{a+1})\genfrac{[}{]}{0pt}{}{2a-1}{a-2}_q$, where $r=\lambda_2$.
At $r=a+1$ this is zero, since the constant and linear coefficients
of the Gaussian polynomial are both one for $a\ge3$. Thus this
endpoint must also be excluded from the strictness assertion
for $r>a$ and $a\ge7$ in both Corollary~4.8 of the preprint
and Corollary~4.4 of the conference paper, in addition to the
listed exception $(a,r)=(8,35)$.
Theorem~\ref{thm:col}, its map
and the two parity arguments come from \cite{Lift}. See also
\cite{Transfers,Recovery} for related transfer maps.

In Section~\ref{md:section} we vary both degree bounds while
keeping the tail fixed. The difference $T-S$ is a sum of
differences of nonnegative integers. The preliminary argument
for proposed result~\ref{md:interval} controls a range of summands.
The sign of the full sum remains open in general.
None of the preceding results uses that argument.

\section{The second row and centered polynomials}\label{sec:center}

Write $\beta=(\lambda_2,\lambda_3,\ldots)$.  We shall compare two spaces of
polynomials of type $\beta$.  Adding a slot makes room for more polynomials,
but on the target side each slot has degree at most $a$.  The point of the
bound $\beta_1\le a+1$ is that at most one degree has to be removed.  We
first describe the two projections that measure these changes.

\subsection{The degree in one slot}

Put $H_d=\{x\in\C^d:\sum_i x_i=0\}$ and $p_i=e_i-\mathbf1/d$ in $H_d$.
We use a matrix with $d$ vector columns $z_i$, called slots, and enough
rows for the partitions under consideration.  On the centered matrices
$\sum_i z_i=0$, the row-highest polynomials of weight $\eta$ realize
$\mathbf S_\eta H_d$, where $\mathbf S$ denotes the Schur functor.
Such a polynomial is homogeneous of degree $\eta_j$ in each row $j$
and is unchanged by
adding an earlier row to a later one with any scalar coefficient.
Indeed the coordinate functions in each row form a copy of $H_d$ by
orthogonal projection, and the assertion follows from the Cauchy
decomposition.  A flag minor of height $l$ uses the first $l$ rows.
Products of flag minors with heights the column lengths of $\eta$ span
this space.  Indeed, if $\ell(\eta)\le d-1$ there is a nonzero such
product, and otherwise the space is zero.  The products span a $\GL(H_d)$-stable
space by multilinearity, and the highest space is irreducible
\cite{FH,Fulton}.

Let $M_d(\eta)=(\mathbf S_\eta H_d)^{\mathfrak S_d}$, with permutations
acting on slots.  Extend a centered polynomial to arbitrary slots by
replacing $z_i$ by $z_i-\frac1d\sum_j z_j$.  Write $M_{d,c}(\eta)$ for
the subspace whose \emph{extension} has degree at most $c$ in each slot.
Varying one slot changes the centered matrix by a matrix of rank at most
one, so each flag minor has degree at most one in that slot.  Thus the
bound is automatic for $c\ge\eta_1$.

For a partition $(dc-|\eta|,\eta)$ we have
\begin{equation}\label{eq:center-mult}
 [s_{(dc-|\eta|,\eta)}]h_d[h_c]=\dim M_{d,c}(\eta).
\end{equation}
Give slot $i$ a new first coordinate $x_i$. Symmetric polynomials
homogeneous of degree $c$ in each enlarged slot realize
$\Sym^d(\Sym^c V)$ for the space $V$ of letters. Set all $x_i=1$.
For a highest vector, invariance under adding multiples of the first row
to the other rows now gives invariance under simultaneous
translation of the slots, so the resulting polynomial comes from the
centered matrices.  Conversely, for a translation-invariant extension $f$
the polynomial
\[
 \Big(\prod_i x_i^c\Big)f(z_1/x_1,\ldots,z_d/x_d)
\]
is defined by the degree bound.  It has first weight $dc-|\eta|$ and
satisfies all the highest-weight conditions.  These operations are inverse.

We may assume $2\le a<b$ and $\ell(\lambda)\le a$.  Indeed $a=1$ and
$a=b$ give equality, and $\Sym^a(\Sym^b V)$ lies in $(\Sym^b V)^{\otimes a}$,
whose constituents have at most $a$ rows by Pieri's rule.  Put $n=a+1$ and
pad $\beta$ to $a$ parts, so $\beta_a=0$.  Under the hypothesis of
Theorem~\ref{thm:row} the propagation argument of
\cite{Width,Sarkar} gives
\begin{equation}\label{eq:center-adj}
 S=\dim M_a(\beta),\qquad T\ge\dim M_{n,a}(\beta),
\end{equation}
with equality on the right at $b=n$.  Indeed $\beta_1\le n\le b$ and
$an-|\beta|\ge n$ since $\ell(\beta)\le a-1$.  In the symmetric algebra
on $\Sym^a V$, multiplication by the $(b-n)$th power of the pure
first-letter generator is injective.  It adds $a(b-n)$ to the first
weight and preserves the other weights.

Deletion of a centered zero slot defines a surjection
\[
 R:M_n(\beta)\longrightarrow M_a(\beta),\qquad
 (Rf)(z_1,\ldots,z_a)=f(z_1,\ldots,z_a,0).
\]
To lift a polynomial, extend it by subtracting the mean and write it
as a sum of monomial orbit sums.  Adjoin one vacant slot to each orbit,
summing each distinct monomial once.  Setting that slot to zero recovers
the original orbit sum.  Restrict to centered matrices upstairs.  Since
deletion commutes with row operations, complete reducibility gives a lift
in the prescribed highest space.  This proves the theorem if $\beta_1<n$.

\subsection{The two extreme degrees}

Suppose $\beta_1=n$.  On the orthogonal splitting
$H_n=H_a\oplus\C p_n$, with $H_a$ supported on the first $a$ labels,
deletion is projection to degree zero in the line.  Denote projection to
degree $n$ by $C$, suppressing the one-dimensional factor.  Its remaining
type is $\beta_{>1}=(\beta_2,\beta_3,\ldots)$, since a horizontal strip
of size $n$ must take one box from every column in the branching rule
\cite{Mac}.  The direction of the last slot in the extension is $p_n$.
Hence on $M_n(\beta)$ we have $\ker C=M_{n,a}(\beta)$ by symmetry.

In concrete terms, for a centered matrix $Z$ on the old slots and
a column vector $w$, consider
\[
             f\big((Z,0)+t\,w p_n^{\mathsf T}\big).
\]
Its constant coefficient is $Rf(Z)$. Its coefficient of $t^n$ vanishes
for every $Z,w$ exactly when $Cf=0$. These are the two coefficients
described in the introduction.

We use these same projections on other types, also before imposing
permutation symmetry.  Our construction of minors
will need at least as many zero rows as full rows. To choose the type, call a row of length $n$ full
and count zero rows among the $a$ parts.  If the full rows of $\beta$
are no more numerous than its zero rows, take $(\theta,\chi)=(\beta,1)$.
Otherwise take
\[
 \theta=(n-\beta_a,\ldots,n-\beta_1),\qquad \chi=\sgn^n .
\]
In either case the numbers $u$ of full rows and $v$ of zero rows of
$\theta$ satisfy $1\le u\le v$.  Write a superscript $\chi$ for the
subspace on which slot permutations act by this character or its
restriction.  In particular, $(\ker R)^\chi$ means the intersection of
$\ker R$ with the $\chi$-space of $\mathbf S_\theta H_n$.

In the first case we seek to realize each value in $C(M_n(\beta))$
by an invariant in $\ker R$.  Subtracting such a correction from any
lift under $R$ gives a lift in $\ker C$.  In the second case we seek to
realize every value in $(\mathbf S_{\theta_{>1}}H_a)^\chi$ by applying
$C$ to $(\ker R)^\chi$ in $\mathbf S_\theta H_n$.  Here
\begin{equation}\label{eq:center-dual}
 \dim(\ker R)^\chi=\dim M_{n,a}(\beta),\qquad
 \dim(\mathbf S_{\theta_{>1}}H_a)^\chi=\dim M_a(\beta).
\end{equation}
Indeed, complementing a partition $\nu$ in width $n$ and rank $\dim H$
gives $\mathbf S_{\nu^c}H\simeq(\det H)^n\otimes(\mathbf S_\nu H)^*$
by highest weights.  With unitary metrics this gives an antilinear
identification, under which the circle acting on $\C p_n$ exchanges
degrees $j$ and $n-j$.  The determinant on $H_n$ restricts to the sign
of a permutation.  This proves the first identity, and the second follows
by complementing $(\beta_1,\ldots,\beta_{a-1})$ on $H_a$.
Thus the proposed realizations suffice in both cases.  For one quadratic
type we shall compare dimensions directly.

\subsection{Testing several slots at once}

Distinguish $k$ labels $I$, where $1\le k\le u$, and write $m=n-k$,
$\theta=(n^k,\gamma)$.  We call the labels in $I$ roots.  Their span
$U_I=\langle p_i:i\in I\rangle$ has orthogonal complement $H_m$ on
the remaining labels.  Order the roots first.  With $X$ the first $k$
rows and $Y$ the remaining rows, define $C_I$ by evaluation at
\begin{equation}\label{eq:center-test}
 X_I=\mathrm{Id}_k,\qquad X_j=-\mathbf1_k/m\quad(j\notin I),
 \qquad Y_I=0,\qquad \sum_{j\notin I}Y_j=0 .
\end{equation}
The rows of $X$ form a basis of $U_I$.  This evaluation extracts the
component of degree $kn$ on $U_I$ and takes values in
$\mathbf S_\gamma H_m$.  Indeed, each of the $n$ columns of the diagram
must take the maximum $k$ entries from $U_I$ to reach this degree.
Successive branching along $k$ basis lines removes one full row at
each step, giving the single component
$(\det U_I)^n\otimes\mathbf S_\gamma H_m$.  Evaluation kills every lower
degree since the $X$ rows alone require $kn$ entries.  It is nonzero
on the indicated component, as a flag minor containing all roots gives
the corresponding lower minor on $Y$.  Thus $C_{\{n\}}$ is $C$ up to
normalization, and root permutations act in the test by $\sgn^n$.

\begin{lemma}[Composition of tests]\label{lem:compose}
Normalize $C$ by the singleton evaluation \eqref{eq:center-test}.
For an ordered list $I$ of $k<u$ roots and $j\notin I$ the
singleton test on the remaining labels satisfies
\[
 C_{(j)}C_I=C_{(I,j)}.
\]
Reordering the roots by $\pi$ multiplies the test by $\sgn(\pi)^n$.
\end{lemma}
\begin{proof}
Let $X_i(I)$ denote the row belonging to root $i$ and
append a new root $j$. Its new row is precisely the singleton row
on the remaining labels, extended by zeros at $I$. For $i\in I$,
\[
 X_i(I)=X_i(I\cup\{j\})-\tfrac1m X_j(I\cup\{j\}).
\]
Every flag minor has height at least $k+1$, so this shear of the
first $k+1$ rows leaves it unchanged. Reordering the roots contributes
one sign in each of the $n$ minors.
\end{proof}

In particular,
if all tests of order $k+1$ vanish, the value at order $k$ has extended
degree at most $n-1$ in each remaining slot.  At $k=u$ the same bound
holds by the width of $\gamma$.

For example, in the first line of Table~\ref{tab:five} we have
$\beta=(6,6,6,0,0)$ and $\theta=(6,6,0,0,0)$. We first match the
two-root tests. The error in the one-root value then has no term of
degree six in any remaining slot. Correcting that error will leave the
two-root tests unchanged.

\begin{proposition}[Interpolation]\label{prop:interpolate}
Retain the choice of $\theta,\chi$ with $1\le u\le v$.
Let $I=(n,i_2,\ldots,i_k)$, $1\le k\le u$, and $m=n-k$.
Suppose $\theta=(n^k,\gamma)$, $\chi|_{\mathfrak S_I}=\sgn^n$
and $(\theta,\chi)\ne((n,2),1)$. If $g\in(\mathbf S_\gamma H_m)^\chi$
has extended degree at most $n-1$ in each slot, there is an
$F\in(\ker R)^\chi$ of type $\theta$ such that
\[
 C_I F=g,\qquad C_J F=0\quad(k<|J|\le u).
\]
\end{proposition}

We prove this proposition in the next three subsections. First we
explain why it suffices. Start with a prescribed single value $h_u$
at label $n$ as in the two cases preceding \eqref{eq:center-dual}.
Write $C_\varnothing=\mathrm{id}$. For $k=u,\ldots,1$ choose
$F_k$ by the proposition and set
\begin{equation}\label{eq:descent}
 g=C_{(i_2,\ldots,i_k)}h_k,\qquad
 C_I F_k=g,\qquad h_{k-1}=h_k-C_{(n)}F_k.
\end{equation}
Here $h_k$ has character $\chi$ under permutations fixing $n$,
and its tests on $k$ further labels vanish whenever defined.
Thus $g$ has the required degree bound, initially by the width of
$\gamma$. By Lemma~\ref{lem:compose} the displayed test of
$h_{k-1}$ vanishes, and equivariance gives this for every ordered
$(k-1)$-tuple. If $n$ is odd and $\chi=1$, we are in the first
case. The invariant input has zero tests of order at least two
by exchange of roots, so we take $F_k=0$ for $k\ge2$.
At the end $h_0=0$, and $\sum_k F_k$ gives the desired correction.

For the proposition it suffices to construct a polynomial $P$ of
type $\theta$ vanishing whenever a centered slot is zero, with
$C_I P=g$ and $C_J P=0$ on every other $k$-set. Indeed take
\[
 F=\frac{1}{k!m!}\sum_{\sigma\in\mathfrak S_n}
                 \chi(\sigma)\,\sigma P .
\]
Only the stabilizer of $I$ contributes at $I$, with each signed
term giving $g$ by the two character conditions. All higher tests
vanish by composition and the degree bound on $g$. This bound is
needed only on the combined value, even if individual summands
have larger degrees.
\subsection{Isolating a test and covering the labels}

Each column of the diagram specifies the height of a minor.
A label chooses a slot of the matrix.
For $A=\{j_0,\ldots,j_l\}$ outside $I$, take the determinant
\begin{equation}\label{eq:center-affine}
 P_A=\det\big((z_i-z_{j_0})_{i\in I},
                    (z_{j_t}-z_{j_0})_{1\le t\le l}\big)
\end{equation}
in the first $k+l$ rows.  At \eqref{eq:center-test} it gives the
affine minor $\det(Y_{j_t}-Y_{j_0})_{t=1}^l$ in the first $l$ lower rows
times $\det(\mathrm{Id}_k+\mathbf1_k\mathbf1_k^{\mathsf T}/m)=1+k/m$.
The empty lower minor is $1$.  At a test $J$ the upper differences
span a space of dimension at most $|J\cap(I\cup A)|$, since all columns
outside $J$ have identical upper entries.  Thus a product with several
factors $P_A$ and $\bigcap A=\varnothing$ vanishes at every $J\ne I$
of size $k$.  We call these factors selectors.

We use the other columns to ensure vanishing on deletion.  An ordinary
flag minor of height $k+l$ on all roots and $l$ other labels evaluates
to the lower minor on those labels.  Alternatively, omit one root and
use a prescribed label $p$ outside $I$ as a pivot along with $l$ more
labels.  Subtracting its column from those $l$ columns gives the lower
affine minor based at $p$, times $\pm1/m$ from the upper determinant.
For any fixed $p$ the differences $e_j-e_p$ form a basis of $H_m$,
so these evaluations span the whole exterior power $\bigwedge^l H_m$.
We can therefore choose the pivot separately after each term of the
preceding expansions.

\begin{lemma}\label{lem:center-pivots}
Suppose $h$ ordinary columns have heights $k+l_i$ with
$0\le l_i\le m-1$ and $H=\max_i l_i$.  Products of lower minors of
heights $l_i$ lie in the span of evaluations of ordinary products using
every label if any of the following conditions holds.
\begin{enumerate}
\item $H+h-1\ge m$.
\item $k\ge2$, $h\ge2$ and $H+h\ge m$.
\item $k=1$, $H+h=m$, $H\ge1$ and at least three of the $l_i$ equal $H$.
\end{enumerate}
\end{lemma}

\begin{proof}
First use a tallest column on all roots and $H$ other labels, then
choose a fresh pivot whenever a label is missing.  This gives the first
case.  In the second use pivots from the start, omitting different roots
in the first two columns.  The first column now uses $H+1$ labels
outside $I$, and both columns together contain every root.

In the third case start with the root and a set $A$ of $H$ other labels.
In the next two tallest columns omit the root and use distinct
pivots $p,q$ from the remaining $m-H=h\ge3$ labels outside $A$.
If either affine minor uses at least two labels outside
$A$, expand the other again with a pivot outside the union already used,
if needed.  This covers at least $H+3$ labels besides the root.
Otherwise the two affine sets are $A\cup\{p\}$ and $A\cup\{q\}$.
In the \emph{evaluation} of the first column replace one $Y_i$, $i\in A$,
by $-\sum_{j\notin I,\ j\ne i}Y_j$.  In each surviving term $i$ has
been replaced by some $j\notin A$.  At least one of $p,q$ differs from
$j$, so its affine set now has two labels outside the changed first
set, namely $i$ and that pivot.  Apply the preceding expansion and use
fresh pivots in the remaining $h-3$ columns.  The centering relation
was used only on evaluations.  Each resulting ordinary product contains
every label before restriction, as required.
\end{proof}

At $k=u\ge2$, if $\gamma_1\le n-2$, use two selectors on distinct
singletons.  Otherwise use a tallest lower column as one selector and
take a singleton disjoint from its set for the other.  This is possible
since $\ell(\gamma)\le m-1-v$.  Varying the set of the first selector
spans its exterior power, since differences with a fixed basepoint
suffice.  The remaining $h=n-2\ge m$ columns satisfy the second case of
Lemma~\ref{lem:center-pivots}.  This realizes the whole lower space since
products of lower flag minors span it, and every ordinary product
covering the labels vanishes on deletion.

\subsection{Several full rows}

Suppose $1\le k<u$.  Then $\gamma$ still has $r=u-k$ full rows.
We turn the degree bound on $g$ into a covering condition by
complementing $\gamma$ in width $n$ on $H_m$. The missing top degree
then becomes a missing constant term. Vanishing on deletion of each
label will let us use minors that collectively contain every label.
We first need to lift
polynomials subject to that condition.

\begin{lemma}\label{lem:center-lift}
A homogeneous polynomial of degree at least $m$ on $\sum_{i=1}^m Y_i=0$
which vanishes whenever one $Y_i$ is zero is a sum of restrictions of
monomials using every slot.
\end{lemma}

\begin{proof}
In the polynomial ring $B$ on $Y_1,\ldots,Y_{m-1}$ let $I_i$ be the
ideal of the coordinates of $Y_i$, where $Y_m=-\sum_{i<m}Y_i$.
Then $J=\bigcap_{i<m} I_i=\prod_{i<m} I_i$ by inspection of monomials.
The obstruction to the asserted lift is the graded module
\[
 (J\cap I_m)/(JI_m)\simeq \operatorname{Tor}_1^B(B/J,B/I_m).
\]
Indeed tensor the inclusion $J\hookrightarrow B$ with $B/I_m$ and
take its kernel.  There is an exact sequence
\[
 0\longrightarrow B/J\longrightarrow D_1\longrightarrow\cdots
 \longrightarrow D_{m-1}\longrightarrow 0,\qquad
 D_j=\bigoplus_{\substack{A\subseteq\{1,\ldots,m-1\}\\ |A|=j}}
             B\Big/\sum_{i\in A} I_i
\]
with alternating restriction maps.  For each monomial this is the
augmented simplex complex on its unused labels, or zero if there are
none.  On every summand with $j<m-1$ the coordinates of $Y_m$ remain
independent linear forms because one entire slot survives.  They form
a regular sequence, so the Koszul resolution of $B/I_m$ gives vanishing
of all positive $\operatorname{Tor}$ with these terms \cite{Eisenbud}.
The successive long exact sequences therefore identify the obstruction
with $\operatorname{Tor}_{m-1}^B(\C,B/I_m)$, since $D_{m-1}=\C$.
After tensoring the Koszul resolution with $\C$, the differentials
vanish. This group is the $(m-1)$st exterior power of the space of
linear generators of $I_m$, concentrated in degree $m-1$.  In higher degree the polynomial lies in $JI_m$,
which gives the desired lift.
\end{proof}

Let $\alpha$ be the complement of $\gamma$ just described.  It has $n$
columns of heights between $v\ge2$ and $d=m-1-r$, with maximum $d$.
As in \eqref{eq:center-dual}, one unitary duality exchanges the two
extreme degrees for each of the $m$ directions $p_i$.  Thus the image
of $g$ in $\mathbf S_\alpha H_m$ vanishes at every centered deletion.
Its degree is at least $n>m-1$.  By Lemma~\ref{lem:center-lift} it lifts
to polynomials using all labels.  We may lift in highest type $\alpha$
by complete reducibility for the row action, since this action preserves
all slot multidegrees.  Expanding in flag minors and retaining the
multidegrees positive at every label gives products whose label sets
cover all $m$ labels.

\begin{lemma}[Complementary columns]\label{lem:complements}
Under the twisted duality from $\alpha$ to $\gamma$, a span of
products of minors on sets $J$ goes to the span of the corresponding
products of affine minors on $J^c$, of heights $m-1-|J|$.
\end{lemma}
\begin{proof}
The original column represents the wedge of the vectors $p_i$, $i\in J$.
Their orthogonal complement in $H_m$ consists of centered vectors
supported on $J^c$, with basis the differences from a fixed element of
$J^c$.  Hence the assertion on a single column follows by Hodge duality.
To see that these replacements respect product relations, take the tensor
product of the column exterior powers.  Multiplication of flag minors
projects onto the unique summand whose highest weight is the sum of the
column weights.  This summand occurs once since the corresponding
highest weight line in the tensor product is one-dimensional.  The tensor
of the Hodge maps gives the twisted duality on this tensor product,
carrying that summand to the corresponding unique summand for the
complementary columns.  It therefore induces the required duality on
products, up to normalization. Nonzero scalars on individual
products do not affect the span.
\end{proof}

\begin{lemma}\label{lem:center-cover}
The covering products of type $\alpha$ on centered slots are spanned by
those in which $r'+1$ columns already cover all labels, with $r'=r$
or $r+1$.  Every remaining column has height at most $m-1-r'$, and
$m-1-r'\ge2$.
\end{lemma}

\begin{proof}
Starting with a tallest column, add a column for each missing label
as needed.  This takes at most $1+m-d=r+2$ columns.  If there is only
one tallest column, take $r'=r+1$.  All other heights are at most
$d-1$, and each is at least $v\ge2$.  We can pad a shorter cover with arbitrary columns.

Otherwise we seek a pair consisting of a tallest column and another
column whose union has size at least $d+2$.  Starting with this pair
reduces the bound to $r+1$, so $r'=r$ works.  Let $J,K$ be the sets of
two tallest columns.  If they coincide, expand one entry in the first
by centering.  The unchanged second column preserves coverage, and in
each surviving product the two sets differ.  We may thus assume
$B=J\cup K$ has size $d+1$.

As $m-d-1=r\ge1$, some third column $L$ meets the complement of $B$.
If it meets it twice, the pair $J,L$ suffices.  Otherwise take
$j\in L\cap B$, possible since $|L|\ge2$.  If $J$ or $K$ omits $j$,
it makes the required pair with $L$.  If both contain $j$, expand
$Y_j$ in the column $J$ by centering.  A replacement outside $B$ makes
the changed column and $K$ a suitable pair.  The only other surviving
replacement uses the unique element of $B\setminus J$.  The changed
column now omits $j$ and makes the required pair with $L$.  Coverage
persists since $K$ retains $j$.
\end{proof}

After Hodge duality the selected columns give affine minors on sets
with empty intersection, so use their selectors \eqref{eq:center-affine}.
Each of the remaining $h=n-r'-1$ lower columns has height at least $r'$,
giving $H+h\ge m+k-1$.  The first case of Lemma~\ref{lem:center-pivots}
applies unless $k=1$ and $H+h=m$.  Then all $h=m-r'\ge3$ lower heights
equal $r'\ge1$, so its third case applies.  This supplies the required
interpolation at every $k<u$.

\subsection{One full row}

\begin{proof}[Last case of Proposition~\ref{prop:interpolate}]
It remains to consider $k=u=1$.  Here $m=a$, $\gamma_1\le m$ and
$\ell(\gamma)\le m-2$.  Suppose first that $|\gamma|\ge3$.  Use two
distinct singleton selectors if $\gamma_1<m$.  If $\gamma_1=m$, use
a tallest lower column for one selector and a disjoint singleton for
the other.  Now $h=m-1$.  For $H\ge2$ the first case of
Lemma~\ref{lem:center-pivots} applies.  For $H=1$ there are at least
three columns of lower height one unless $m=3$ and $\gamma=(3)$.
Indeed when $\gamma_1=m$ we have kept $m-1$ positive columns, and
when $\gamma_1<m$ we have kept all positive columns.  Thus the third
case of the lemma suffices apart from this exception.

For $m=3$, $\gamma=(3)$, the character is trivial since $n=4$.
The symmetric centered cubic space in three variables has dimension
one, generated by their product.  Write $o$ for the root and $i,j,k$
for the other labels.  Use selectors on $\{i,j\}$ and $\{k\}$, and
ordinary minors $[o\,i][j\,k]$, where $[i\,j]=X_iY_j-X_jY_i$.
The evaluation is a fixed nonzero multiple of
$Y_i(Y_j-Y_k)(Y_i-Y_j)$.  Its sum over the six assignments of $i,j,k$
at $(1,1,-2)$ is $-18$, since only the two terms with $Y_j=-2$
contribute.  Averaging therefore gives the required span.

Suppose $|\gamma|\le2$.  For nontrivial $\chi$, $m$ is even.  If $m=2$
only the empty type is possible, and for $m\ge4$ each monomial on
unrestricted slots omits two labels whose transposition kills its sign
average.  Thus the desired sign space is zero.  For trivial $\chi$ and
empty $\gamma$, the polynomial $\prod_i X_i$ vanishes on deletion and
has nonzero test.  There is no centered linear invariant.  In degree
two the invariants in the tensor square of $H_m$ are spanned by the
symmetric metric, since the two orbits of ordered pairs give the diagonal
and off-diagonal sums and centering makes them opposites.  Only
$\gamma=(2)$ occurs, with multiplicity one. \end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:row}]
In the excluded case $\theta=(n,2)$ and $n\ge4$.  It suffices to exhibit
one nonzero invariant in $\ker R$ of this type.  Indeed in the first
case of our choice of $\theta$, $C$ has rank at most one, so
\[
 \dim\ker C\ge\dim M_n(\beta)-1\ge\dim M_a(\beta)
\]
by surjectivity of $R$.  In the second case \eqref{eq:center-dual}
gives $\dim M_a(\beta)=1$, and the exhibited vector gives
$\dim M_{n,a}(\beta)\ge1$.

For centered rows $X,Y$ put
\begin{equation}\label{eq:center-witness}
 H_{ij}=\sum_{\substack{p,q\notin\{i,j\}\\p\ne q}}
             (X_i-X_p)(X_j-X_q),\qquad
 f=-\sum_{i<j} H_{ij} Y_iY_j\prod_{s\ne i,j}X_s .
\end{equation}
The polynomial $f$ is symmetric and vanishes on deletion.  Since
$H_{ij}=H_{ji}$ and $\sum_{j\ne i}H_{ij}=0$ by exchanging $j$ and $q$,
\[
 \sum_j X_j\frac{\partial f}{\partial Y_j}
 =-\sum_i Y_i\Big(\prod_{s\ne i}X_s\Big)\sum_{j\ne i}H_{ij}=0 .
\]
Hence $f$ is highest of type $(n,2)$.  For $Y=e_1-e_2$,
$X_1=X_2=n-2$ and all other $X_s=-2$, its value is
$(n-2)(n-3)n^2(-2)^{n-2}\ne0$.  This proves the remaining dimension
bound and completes the proof by \eqref{eq:center-adj}.
\end{proof}

\subsection{Failure of surjectivity after imposing the degree bound}

The quadratic case shows why the argument ends with a dimension
comparison.  In
\eqref{eq:center-witness} the four labels in each summand of $H_{ij}$
are distinct.  At a single test all but one of the $X_s$ coincide,
so one of the two differences is zero.  Thus $Cf=0$ as well as $Rf=0$.

\begin{proposition}\label{prop:deletion}
Let $b=n=a+1\ge4$ and $\lambda=(an-n-2,n,2)$.  Then $S=T$, but
centered deletion $R:M_{n,a}((n,2))\to M_a((n,2))$ has rank $S-1$.
\end{proposition}

\begin{proof}
First compute the kernel of deletion on the unrestricted space
$M_n((n,2))$.  Before centering, the difference between the graded
characters of the symmetric polynomials on $n$ and $n-1$ slots counts
unordered lists of $n$ positive-degree monomials.  Indeed the lists with
a vacant slot correspond to the lists on $n-1$ slots.  The first three
terms, of degrees $n,n+1,n+2$, are
\[
 h_n,\qquad h_{n-1}h_2,\qquad h_{n-1}h_3+h_{n-2}h_2[h_2].
\]
The last two summands distinguish one cubic from two quadratics.
The mean of the slots contributes a polynomial algebra on one copy
of the letter space, so centering multiplies the character difference
by $\sum_{i\ge0}(-1)^i e_i$.  By surjectivity the kernel dimension is
therefore the coefficient of $s_{(n,2)}$ in
\[
 h_{n-1}h_3+h_{n-2}h_2[h_2]-e_1 h_{n-1}h_2+e_2 h_n .
\]
By Pieri's rule the first term contributes one and the second two,
using $h_2[h_2]=s_4+s_{(2,2)}$.  The third subtracts two through
$(n-1,2)$ and $(n,1)$, and the last contributes zero.  Thus $\ker R$
is spanned by $f$.

It remains to check that the upper projection has rank one.  Consider
the symmetric highest polynomial
\[
 G=\sum_{i\ne j} X_i^{n-2}(X_iY_j-X_jY_i)^2 .
\]
At $X=p_n$ and $Y_n=0$, with $\sum_{j<n}Y_j=0$, its value is
\[
 n^{-n}\big((n-1)^n+(-1)^n((n-1)^2+2(n-1))\big)
                 \sum_{j<n}Y_j^2 .
\]
Here the three contributions come from $i=n$, $j=n$ and the remaining
ordered pairs, for which $\sum_{i,j<n}(Y_i-Y_j)^2=2(n-1)\sum_{j<n}Y_j^2$.
This test differs from \eqref{eq:center-test} only by a rescaling of
the first row.  It is nonzero since $(n-1)^n>n^2-1$ for $n\ge4$.
Consequently $C$ has rank one.  Both its kernel and the image of $R$
have dimension $\dim M_n((n,2))-1$, giving $T=S$.  The line spanned
by $f$ lies in $\ker C$, so restricting $R$ to this kernel gives
rank $S-1$.
\end{proof}

\begin{corollary}\label{cor:deletion-dual}
Let $b=n=a+1$ be even with $n\ge6$, and put
\[
 \lambda=(n+2,n^{a-2},n-2),\qquad \beta=(n^{a-2},n-2).
\]
Then $S=T=1$ and centered deletion $R:M_{n,a}(\beta)\to M_a(\beta)$
has rank zero.
\end{corollary}

\begin{proof}
In rank $a-1$ the complement of $\beta$ in width $n$ is $(2)$.
The determinant twist on permutations is trivial since $n$ is even,
so $S=\dim M_a((2))=1$.  In rank $a$ the complement is $(n,2)$.
The unitary duality used in \eqref{eq:center-dual} exchanges degrees
$0$ and $n$ on $\C p_n$.  Hence $M_{n,a}(\beta)$ corresponds to the
kernel of unrestricted deletion on $M_n((n,2))$, which is the line
spanned by $f$ in \eqref{eq:center-witness}.  This gives $T=1$.
Since the degree-$n$ projection of $f$ vanishes, the corresponding line
in $M_{n,a}(\beta)$ has zero degree-$0$ projection.  This is exactly
vanishing under deletion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
We consider $R:M_{n,a}(\beta)\to M_a(\beta)$.
Below width $n$ there is no degree restriction. At width $n$, when
$\theta=\beta$, the correction in \eqref{eq:descent}
puts every lift in $\ker C$ except possibly for $\theta=(n,2)$.
When $\theta$ is the complement, the antilinear identification in
\eqref{eq:center-dual} carries deletion on $\ker C$ to the degree-$n$
projection on $(\ker R)^\chi$, with their targets identified by
complementation on $H_a$. Proposition~\ref{prop:interpolate} and \eqref{eq:descent}
give surjectivity of that projection except possibly for $\theta=(n,2)$ with $\chi=1$.
Complementing back gives the second family, with the same shape as
the first when $n=4$. Proposition~\ref{prop:deletion} and
Corollary~\ref{cor:deletion-dual} give the two defects.
\end{proof}

\subsection{Deletion with a common degree bound}\label{sec:common}

The problem with deletion is the change in the degree bound.
One can see this directly at every gap. Fix a tail $\beta$.
Let $L$ sum the translation-invariant extension of a polynomial
in $M_{a,a}(\beta)$ over all $a$-subsets of $b$ slots. Then
$L$ takes values in $M_{b,a}(\beta)$. Let $R_g$ set the last
$g=b-a$ slots to zero on centered inputs and write $\Pi$ for
orthogonal projection onto $H_a$. If $P_J$ projects onto the
coordinates indexed by $J\subseteq\{1,\ldots,a\}$, then
\[
 R_g L=1+\sum_{s=1}^{\min(a,g)}\binom gs
      \sum_{|J|=s}\mathbf S_\beta
          \bigl(\Pi(1-P_J)\Pi|_{H_a}\bigr)\ \ge\ 1.
\]
In fact, choosing $s$ of the new zero slots omits exactly $s$
old slots. Recentering the remaining inputs gives the indicated
compression. Each compression is positive semidefinite. The same
holds for its tensor powers and their Schur summands. This is an operator inequality on
the uncapped space $M_a(\beta)$, using the same subset sum without
a degree restriction. We need only its quadratic form on
$M_{a,a}(\beta)$.
Thus $L$ is injective. This deals with the part of $M_{a,b}(\beta)$
already satisfying the smaller cap $a$.

\topic{A test at successive degrees}
One can isolate the remaining difficulty on cokernels.
Let $\phi_k:\Sym^k(\Sym^a V)\to\Sym^a(\Sym^k V)$ be restriction
to products of $a$ linear forms, with kernel $I_k$ and cokernel
$C_k$. Here we restrict degree-$k$ polynomials to products of $a$
forms. In Section~\ref{bd:section} the polynomial degree is $a$
and the number of factors is $b$. Use brackets for highest weight spaces. For
$\lambda^{(k)}=\lambda-a(b-k)e_1$, read a nondominant label as zero.
Multiplication by the pure first-letter generator in $\Sym^a V$
intertwines restriction with multiplication by one first letter
in each of the $a$ slots. In the centered description this is
the inclusion for two successive caps. Suppose that the induced maps
\[
 C_{k-1}[\lambda^{(k-1)}]\longrightarrow C_k[\lambda^{(k)}]
 \quad\text{are onto for }a<k\le\min(b,\lambda_2).
\]
Then $T\ge S$. Indeed, for $k>\lambda_2$ every highest vector
in the target already satisfies the preceding cap, by the flag
minor bound. If the old label is nondominant, homogenizing a
nonzero vector would give a highest vector of that weight, which
is impossible. The maps on kernels are injective because the
symmetric algebra is a domain. At $k=a$ the kernel and cokernel
have equal multiplicities, so
\[
 \dim C_b[\lambda]\le\dim C_a[\lambda^{(a)}]
 =\dim I_a[\lambda^{(a)}]\le\dim I_b[\lambda].
\]
Their final difference is $T-S$ in the order kernel minus cokernel.
Surjectivity on these cokernels for the whole indicated range
is a sufficient condition. Surjectivity of ordinary deletion
does not supply it.

\section{What happens to the missing dimension?}\label{sec:return}

Fix $a\ge3$ and keep the tail $\beta=(a+1,2)$ as $b$ increases.
At $b=a+1$ the two multiplicities are equal, but the deletion map
has a one-dimensional cokernel. What changes when we add a second
variable?

\begin{proposition}\label{prop:return}
For $b>a\ge3$ and $\lambda=(ab-a-3,a+1,2)$ one has
\[
 T-S=\begin{cases}0& b=a+1,\\1& b\ge a+2.\end{cases}
\]
At $b=a+2$, deleting two zero slots gives a surjection
$M_{a+2,a}(\beta)\to M_a(\beta)$ with a one-dimensional kernel.
\end{proposition}

\begin{proof}
Put $g=b-a$. Proposition~4.7 of \cite{DIP}, with $n=a$, $d=b$
and $r=a+1$, gives
\[
 T-S=[q]\,(1-q^g)\genfrac{[}{]}{0pt}{}{a+b-2}{a-1}_q
 \frac{(1-q^{b-1})(1-q^{a-1})}{(1-q^b)(1-q^a)} .
\]
The fraction equals $1$ modulo $q^2$ because $a\ge3$.
The Gaussian binomial has constant and linear coefficients one.
This gives the two values of $T-S$.

Write $n=a+1$. We show that the first deletion maps $M_{n+1,a}(\beta)$
onto the \emph{uncapped} space $M_n(\beta)$. Take a lift in $M_{n+1}(\beta)$
by the orbit-sum argument of Section~\ref{sec:center}. The obstruction
to the cap is its degree-$n$ projection along $p_{n+1}$.
By horizontal-strip branching this projection has remaining type $(2)$,
and $\dim M_n((2))=1$ since the only symmetric quadratic on centered
scalars is a multiple of the sum of squares. On centered rows $X,Y$ set
\[
 D(X,Y)=\sum_{i=1}^{n+1} Y_i^2\prod_{j\ne i} X_j .
\]
This polynomial is symmetric and highest of type $(n,2)$, since
$\sum_i X_i\partial_{Y_i}D=2(\prod_j X_j)\sum_iY_i=0$.
It vanishes when one slot is zero. To see that its degree-$n$ projection is nonzero,
take $X=(1,\ldots,1,-n)$, a multiple of $p_{n+1}$, and
$Y=(1,-1,0,\ldots,0)$. Then $D=-2n$.
Subtracting a multiple of $D$ corrects any lift. A second unrestricted
deletion maps onto $M_a(\beta)$. The multiplicity formula and
\eqref{eq:center-mult} give the kernel dimension.
\end{proof}

Thus for $\lambda=(22,6,2)$, deletion from six slots to five has
rank five. For $(27,6,2)$, deletion from seven slots to five has
rank six. In the second calculation the intermediate space has
no degree bound.

\section{Two complete columns}\label{sec:columns}

Suppose that $b=a+1$. The map $M$ of \cite[Sections~8--9]{Lift}
is the sparse transfer $\mathcal T$ of Theorem~\ref{thm:col}.
We give another proof of the injectivity established there
for $\lambda_a\ge2$. At $\lambda=(a^2-1,a+1)$, $a\ge3$,
$\mathcal T$ fails to be injective \cite[Section~9]{Lift},
although Theorem~\ref{thm:row} applies. We remove exactly two columns throughout this
range and construct preimages under $\mathcal T^*$. Keeping both
determinants on the old slots gives a positive semidefinite form.
To recover its kernel we allow the new slot to enter one determinant.
The two parity arguments of \cite[Sections~4--7]{Lift} take a
different form here. For even residual degree we compute the sign of
the mixed terms in a quotient of the polynomial ring on three slots.
For odd residual degree a single evaluation tests the required
symmetry on every highest line.

\subsection{Removing the columns}

For $a=1$ the transfer polarizes a quadratic and gives twice the
original quadratic on the diagonal. Assume $a\ge2$. The source has
no constituent with more than $a$ rows by Pieri's rule. We may work
in coordinate dimension $a$. Indeed, a highest vector of weight
$\lambda$ uses only the first $\ell(\lambda)$ coordinate rows, and
the transfers and slot permutations preserve the polynomial ring
on those rows. A nonzero kernel on a $\lambda$-isotypic component
would contain such a vector.

Write $V=\C^a$, $X=(x_1,\ldots,x_a)$ and $\Delta=\det X$. The two
general linear groups acting on coordinates and on slots commute.
By the Cauchy decomposition \cite{FH,Mac}, the multiplicity space
of $\mathbf S_\lambda V$ in the matrix polynomial ring is the
slot module $\mathbf S_\lambda\C^a$. If $\lambda_a\ge2$,
multiplication by $\Delta^2$ identifies the summand of type
$\lambda-(2^a)$ with this one. Indeed it is injective and twists
both actions by the square of the determinant, giving exactly the
required modules on both sides. It raises each slot degree by two
and preserves permutation symmetry. Thus the subspace we need to
recover is contained in $\Delta^2\mathcal R$, where
\[
   D=a-1,\qquad \mathcal R=\Sym^a(\Sym^D V).
\]
We view $\mathcal R$ as the symmetric polynomials of degree $D$
in each old slot.

As in \cite[Sections~1 and~3]{Transfers}, use the Fischer inner
product, in which monomials are orthogonal
and a monomial of exponent vector $\alpha$ has squared norm
$\alpha!$. Then $E_{p,q}^*=E_{q,p}$. If $B$ has slot degrees
$d_p,d_q$, the commutator gives
\begin{equation}\label{eq:col-gap}
   \|E_{p,q}B\|^2-\|E_{q,p}B\|^2=(d_q-d_p)\|B\|^2 .
\end{equation}
In particular a transfer is injective if the donor has larger
degree than the recipient. When both degrees are $d$ and one
transfer kills $B$, the reverse transfer also kills it. The two
elementary unipotent subgroups therefore fix $B$, so the slot
group on this pair acts on $B$ by $\det^d$.

\subsection{Recovering the input}

Let $s_{pq}$ interchange slots $p,q$. With $u$ the new slot, put
\[
   G=\prod_{j=1}^a E_{u,j},\qquad
   G_i=\prod_{j\ne i}E_{u,j},\qquad
   G_{ij}=\prod_{l\notin\{i,j\}}E_{u,l}\quad(i\ne j).
\]
All the factors commute. On symmetric target polynomials $Q$ the
adjoint of $\mathcal T=\Av_{a+1}G$ is
\begin{equation}\label{eq:col-adjoint}
  \mathcal T^*Q=[A_1\cdots A_a]\,Q(X,XA),\qquad
  XA=\sum_{j=1}^a A_jx_j .
\end{equation}
Indeed the average is an orthogonal projection fixing $Q$. The
coefficient differentiates the new slot once in each old direction,
which applies $G^*$ and exhausts the degree in $u$. The result is
already symmetric in the old slots. Each extracted exponent is one,
so no factorial occurs.

For $F\in\mathcal R$ fix an index $i$ and set $Z_i=G_iF$,
$Z_{ij}=G_{ij}F$. Let $\Delta_i$ be $\Delta$ with $x_i$ replaced
by $x_u$. Consider the two maps
\[
    \Phi_0 F=\Av_{a+1}\bigl(\Delta^2 GF\bigr),\qquad
    \Phi_1 F=\Av_{a+1}\bigl(\Delta\Delta_i Z_i\bigr).
\]
The two placements of the determinants are those of
\cite[Sections~2, 4--5]{Lift}, up to the sign convention for a
replaced column. The sum in \cite[eq.~(13)]{Recovery} is $(a+1)\Phi_0 F$ with
our normalization. In the second product $Z_i$ has degree $D$ in
$u,i$ and $D-1$ elsewhere, so both products have degree $a$ in
every slot. Upon
substituting $x_u=XA$, each permuted determinant is $\Delta$ times
a polynomial in $A$. Consequently
\[
    LQ=\Delta^{-2}\mathcal T^*Q
\]
is a well-defined map to $\mathcal R$ on the sum of the two images.
It suffices to show that $L$ is onto. This places $\Delta^2\mathcal R$
in $\operatorname{im}\mathcal T^*=(\ker\mathcal T)^\perp$.

\begin{lemma}\label{lem:col-pairings}
For $F,F'\in\mathcal R$ we have
\begin{align}
 (a+1)\langle F,L\Phi_0 F'\rangle
    &=\langle GF,GF'\rangle,\label{eq:col-first}\\
 (a+1)\langle F,L\Phi_1 F\rangle
    &=\langle Z_i,(1+s_{ui})Z_i\rangle
       -\sum_{j\ne i}\langle Z_{ij},s_{uj}Z_i\rangle .
       \label{eq:col-second}
\end{align}
\end{lemma}

\begin{proof}
Write the full average as
\[
  \Av_{a+1}=\frac{1}{a+1}\Av_a
      \left(1+\sum_{j=1}^a s_{uj}\right).
\]
The old-slot average acts \emph{after} each representative, since
the second product singles out $i$. It commutes with the coefficient
extraction in \eqref{eq:col-adjoint} by permuting the $A_j$ along
with the old slots. Division by $\Delta^2$ also commutes with it.
Thus we may omit this last average when pairing with $F$.

In the first product, $s_{uj}$ gives the factor $A_j^2$ after
substitution and division. Only the identity can contribute, giving
$G^*GF'$ and hence \eqref{eq:col-first}. In the second product
the identity and $s_{ui}$ both give $A_i$. For $j\ne i$ the
transposition $s_{uj}$ gives $A_j$ from $\Delta$ and $-A_i$ from
$\Delta_i$. Indeed the second determinant now has $x_j$ in position
$i$ and $XA$ in position $j$, so its only surviving term exchanges
two columns. The remaining coefficient extractions apply $G_i^*$
in the first two cases and $G_{ij}^*$ in the last. Moving these
adjoints across the inner product gives \eqref{eq:col-second}.
\end{proof}

Put $K=\ker(G|_{\mathcal R})$. By \eqref{eq:col-first},
$L\Phi_0$ has image $K^\perp$ in $\mathcal R$. The kernel can be
nonzero. For $a=3$ we have $\Delta^2\in\mathcal R$ and
$G\Delta^2=0$, since two of the three derivatives must replace
columns of the same determinant by $x_u$. We treat even $D$
by showing that the second map recovers the missing directions.
For odd $D$ we show that $K=0$.

\subsection{Even residual degree}

\begin{lemma}\label{lem:col-even}
If $D$ is even and $0\ne F\in K$, then
\[
     (a+1)\langle F,L\Phi_1 F\rangle\ge 2\|Z_i\|^2>0 .
\]
\end{lemma}

\begin{proof}
The $D$ transfers in $G_i$ have donor degree $D$ and successive
recipient degrees $0,\ldots,D-1$, so $Z_i\ne0$ by
\eqref{eq:col-gap}. Since $E_{u,i}Z_i=0$ and the degrees at $u,i$
are both $D$, this pair acts by $\det^D$. Thus $s_{ui}Z_i=Z_i$.
It remains to show that each mixed term
$\langle Z_{ij},s_{uj}Z_i\rangle$ in \eqref{eq:col-second}
is nonpositive.

Fix $j\ne i$. Decompose the polynomials of the given total degree
in $u,i,j$ into orthogonal irreducible modules for the group
mixing those three slots. This is possible since the unitary
subgroup preserves the Fischer inner product. In one summand let
$B$ be the component of $Z_{ij}$ and suppose $B\ne0$. Its weight
in the order $u,i,j$ is $(D-1,D,D)$. Thus $E_{u,j}B$, the component
of $Z_i$, is nonzero by \eqref{eq:col-gap}. Its first two slots
carry $\det^D$. By the interlacing rule for restriction from
$\GL_3$ to $\GL_2$, the middle part of the highest weight is $D$,
and the pair type $(D,D)$ occurs once. The total degree leaves
precisely the possibilities
\[
       (D+t,D,D-1-t),\qquad 0\le t\le D-1 .
\]

To compute the mixed term, use formal generators $\xi_l$ of the
standard three-dimensional slot module and $\eta_l$ of its dual,
for $l=u,i,j$. Set $z_l=\xi_l\eta_l$. The summand is the
$\det^D$ twist of the bidegree $(t,t+1)$ part of
\[
   \C[\xi_u,\xi_i,\xi_j,\eta_u,\eta_i,\eta_j]/(z_u+z_i+z_j).
\]
Indeed $\xi_u^t\eta_j^{t+1}$ survives as a highest vector of
weight $(t,0,-t-1)$ before twisting. Subtracting the dimension
in bidegree $(t-1,t)$ from that in bidegree $(t,t+1)$ gives
$(t+1)(t+2)(2t+3)/2$, the Weyl dimension of this type. The ring
is a domain since the bilinear relation has rank three and is
irreducible.

An invariant Hermitian form on this irreducible module for the
unitary group is unique up to a positive scalar, so orthogonal
projection can be computed in this model. Here $E_{u,j}=\xi_u\partial_{\xi_j}-\eta_j\partial_{\eta_u}$.
The line of pair type $(D,D)$ on $u,i$ is spanned by $\eta_j z_j^t$,
with the twist understood. Its preimage in weight $(D-1,D,D)$ is
spanned by
\begin{equation}\label{eq:col-preimage}
   B_t=\eta_u\,\frac{z_i^{t+1}-(-z_j)^{t+1}}{(t+1)z_u},
   \qquad z_u=-z_i-z_j .
\end{equation}
The quotient is polynomial by the difference of powers. To check it,
observe that $E_{u,j}$ kills $\eta_u/z_u=1/\xi_u$ in the fraction
field and sends $z_j$ to $\xi_u\eta_j$. Hence
$E_{u,j}B_t=\eta_j(-z_j)^t$, and uniqueness follows from
\eqref{eq:col-gap}. Interchanging $i,j$ multiplies $B_t$ by
$(-1)^t$, since the twist has even exponent. As $Z_{ij}$ is
symmetric in $i,j$, only even $t$ occurs.

Now $s_{uj}E_{u,j}B_t=\eta_u z_u^t$ is fixed by $\SU_2$ on
$i,j$. We can therefore project $B_t$ onto the fixed space when
forming the inner product. Write $\Pi$ for this orthogonal projection,
given by averaging over that group. For $l=i,j$,
\[
        \Pi z_l^m=\frac{(z_i+z_j)^m}{m+1}.
\]
Indeed, before passing to the quotient, $z_l^m$ represents a
rank-one coordinate projection on $\Sym^m\C^2$ and $(z_i+z_j)^m$
represents the identity. Averaging gives a scalar by irreducibility
and preserves the trace. Since $t$ is even, the numerator in
\eqref{eq:col-preimage} is $z_i^{t+1}+z_j^{t+1}$. Multiplying first
by the invariant $z_u$, averaging and then cancelling $z_u$ gives
\[
     \Pi B_t=-\frac{2}{(t+1)(t+2)}\,\eta_u z_u^t .
\]
Thus $\Pi B$ is a negative real multiple of $s_{uj}E_{u,j}B$.
This proves the required sign on each summand and hence on their
orthogonal sum.
\end{proof}

\subsection{Odd residual degree}

\begin{lemma}\label{lem:col-odd}
For odd $D\ge1$ and in any finite coordinate dimension,
$\prod_{j=1}^{D+1} E_{x,j}$ is injective on symmetric polynomials
of degree $D$ in each of $D+1$ slots, where $x$ is a new slot.
\end{lemma}

\begin{proof}
Suppose the product kills a nonzero $F$. Reserve two old slots
$v,w$ and use two new slots $x,y$. Denote the slots also by their
column vectors. Put
\[
       H=\prod_{j\notin\{v,w\}} E_{x,j} E_{y,j}F .
\]
First transfer to $x$, then to $y$. The $D-1$ donors have degree
$D$ in the first round and $D-1$ in the second. Each recipient has
degree at most $D-2$ before a transfer, so $H\ne0$ by
\eqref{eq:col-gap}. For $D=1$ both products are empty. The result
is symmetric in $v,w$ and in $x,y$, with degrees $D,D,D-1,D-1$
in that order.

We claim that
\[
     E_{x,v}E_{x,w}H=0,\qquad E_{x,v}E_{y,v}H=0 .
\]
The first identity follows by commuting the transfers and using
the hypothesis. For the second put $B=E_{x,v}E_{y,v}H$, which
vanishes by degree if $D=1$. Both $E_{x,w}B$ and $E_{y,w}B$
vanish by the hypothesis, since either operation completes a
transfer from every donor to one recipient. All three degrees
at $x,y,w$ equal $D$. The reverse transfers therefore kill $B$
as well, and their commutators give both transfers between $x,y$.
Thus $B$ transforms by $\det^D$ on these three slots. It is
symmetric in $x,y$, so oddness of $D$ forces $B=0$.

It follows that $A=E_{x,v}H$, nonzero by \eqref{eq:col-gap},
transforms by $\det^D$ on $(x,w)$ and $\det^{D-1}$ on $(v,y)$.
Indeed $E_{x,w}A=E_{y,v}A=0$ and the degrees agree within
each pair. Moreover, for $\sigma=(v\,w)(x\,y)$ we have
\begin{equation}\label{eq:col-sym}
         \sigma E_{y,w}A=E_{y,w}A ,
\end{equation}
since the permutation exchanges the commuting transfers
$E_{y,w},E_{x,v}$ and fixes $H$.

We show that these conditions are incompatible. Take any nonzero
coefficient in the remaining slots and, if necessary, enlarge the
coordinate space $V$ to dimension at least four by ignoring extra
coordinates. The pair characters identify the four-slot space by
Cauchy with
\[
       \mathbf S_{(D,D)}V\otimes\mathbf S_{(D-1,D-1)}V .
\]
Equation \eqref{eq:col-sym} defines a coordinate submodule, so a
nonzero solution would give a highest vector solution.

By the Littlewood--Richardson rule \cite{Fulton}, the product is
multiplicity free, with shapes
\[
    (2D-1-r,\,2D-1-s,\,s,\,r),\qquad 0\le r\le s\le D-1 .
\]
Indeed, remove $(D,D)$ and let $\alpha,\beta$ be the first two
skew row lengths. These rows contain only ones and only twos,
respectively, by the lattice word and column conditions. There
are at most two more rows, of lengths $s,r$ with $s\le D$, since
no skew column has three boxes. The fourth row contains only twos,
with ones above them. Thus $D-1-\alpha\ge r$. The $D-1-\beta-r$
twos of row three are read before its ones, giving
$\alpha-\beta\ge D-1-\beta-r$. Hence $\alpha=D-1-r$ and
$\beta=D-1-s$ by size. The forced filling, with $r$ ones followed
by $s-r$ twos in row three, satisfies the rules for each stated pair.

Set $P=x\wedge w$, $Q=v\wedge y$ and
\[
     R=P_{12}Q_{13}-P_{13}Q_{12},\qquad
     M=\det(x,w,v,y)_{1234}.
\]
Subscripts indicate coordinate rows. For $h=D-s$ and $k=s-r$,
the highest line of the indicated type is spanned by
\[
        M^r P_{12}^{h}Q_{12}^{h-1}R^k .
\]
The pair degrees are $r+h+k=D$ and $r+h-1+k=D-1$.
The row weight follows since $R$ contributes $(2,1,1)$.
All factors are nonzero and unchanged by adding earlier rows to
later ones. In $R$ the two terms from adding row two to row three
cancel.

Since $\sigma$ is even and $E_{y,w}M=0$, we may cancel $M^r$
in \eqref{eq:col-sym} as a polynomial \emph{before} evaluating at
the dependent columns
\[
       x=e_1,\qquad w=e_2,\qquad
       y=e_1+e_2,\qquad v=e_1+e_3 .
\]
Here $P_{12}=Q_{12}=1$, $P_{13}=0$, $Q_{13}=-1$ and $R=-1$.
Since $E_{y,w}P=x\wedge y=P$ at this point and $E_{y,w}Q=0$,
the right side after cancellation is
$(h+k)(-1)^k$. At the permuted point $P'=-Q$, $Q'=-P$ and
$R'=1$. The derivative changes $P'$ by $y\wedge x=Q'$, so the
derivative of $R'$ is zero. Since $P'_{12}=Q'_{12}=-1$, the
left side equals $-h$. These values differ in sign for $k=0$
and in absolute value for $k>0$, contradicting \eqref{eq:col-sym}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:col}]
For odd $D$, Lemma~\ref{lem:col-odd} gives $K=0$, so
$L\Phi_0$ is onto. For even $D$ consider the map
\[
  K^\perp\oplus K\longrightarrow\mathcal R,\qquad
  (v,w)\longmapsto L\Phi_0 v+L\Phi_1 w .
\]
If the sum vanishes, pairing with $w$ eliminates the first term
by \eqref{eq:col-first}. Lemma~\ref{lem:col-even} forces $w=0$,
and then \eqref{eq:col-first} gives $v=0$. The map is onto by
equality of dimensions. Thus in either parity the image of
$\mathcal T^*$ contains $\Delta^2\mathcal R$. This proves the
asserted injectivity, and equivariance gives $T\ge S$.
\end{proof}

\section{A kernel in three rows}
Theorem~\ref{thm:col} has a hypothesis on the last row. An obstruction
with two rows and equal multiplicities is given in \cite[Section~9]{Lift}.
Even a surplus of target copies cannot ensure injectivity.

\begin{proposition}[Computer-assisted]\label{prop:rank}
For $(a,b)=(5,6)$ and $\lambda=(12,12,6)$, the sparse transfer on
highest vectors has rank four, although $S=5$ and $T=6$.
\end{proposition}
\begin{proof}
Write $[ij]$ and $[klm]$ for flag minors of heights two and three
in the five old slots. For $i<j$ put $A_{ij}=[ij][klm]$ with $k<l<m$
the complementary labels. Each $A_{ij}$ uses every slot once and
has highest weight $(2,2,1)$. With $A=A_{12}$, $B=A_{13}$,
$C=A_{14}$ and $D=A_{34}$, take the slot averages $F_1,\ldots,F_5$ of
\[
 A^6,\qquad A^4B^2,\qquad A^4D^2,\qquad (ABC)^2,\qquad (ABD)^2.
\]
The following combination is nonzero and lies in the kernel.
\[
 U=491F_1+13950F_2-55125F_3-48600F_4+132300F_5 .
\]
The images of the first four vectors are independent.
Appendix~\ref{app:rank} verifies both assertions by integer arithmetic
and computes the multiplicities. Since $S=5$, this proves the claim.
\end{proof}

\section{What the canonical map detects below two rows}\label{bd:section}

Write $\tau=(\lambda_3,\lambda_4,\ldots)$ and $\delta=|\tau|$.
For distinct binary roots, variations of the linear factors give
arbitrary first derivatives in the other variables. To isolate
a second derivative, we let two roots coincide and vary the
corresponding factors in opposite directions. We use the
Wronskian argument of \cite[Lemma 2.1]{Peng} with a second
projective factor to keep track of the column of the hook.

\begin{proof}[Proof of Theorem~\ref{bd:hook}]
Let $U$ be the plane of binary linear forms, $V_i=\Sym^i U$.
Write a form as $A+B(z)+C(z,z)+\cdots$, where $z$ denotes the other
variables. The coefficients here have binary degrees $b,b-1,b-2$.
For $A=\prod l_i$ with distinct roots the products omitting one
$l_i$ form a basis of $V_{b-1}$, by evaluation at those roots.
Thus products realize every $B$ over such $A$. A highest vector
with column tail uses only $A,B$ by Pieri, proving injectivity.
For equality, use $[j]=(1-q^j)/(1-q)$ and
$[j]!=\prod_{k=1}^j[k]$. In the alphabet $(1,q,z)$ the coefficient
of the transverse column of height $j$ in $h_a[h_b]$ is
\[
 q^{\binom j2}\frac{[a+b-j]!}{[j]![a-j]![b-j]!}.
\]
Indeed $j$ linear factors contribute $\bigwedge^j V_{b-1}$, the
rest $\Sym^{a-j}V_b$. A negative factorial in a denominator gives
zero. The expression is symmetric in $a,b$, and only columns
contribute to a column after the cross factors of the Weyl
denominator are applied.

It remains to consider $\tau=(2,1^r)$, with $r+3\le a$ since
the source has at most $a$ rows. Put $d=a-r-1$. The first row
of the hook admits at most one horizontal strip of size two
in a succession of Pieri additions. Removing it leaves $(1^r)$.
Thus the part involving $C$ is determined by the coefficient of
$C_{11},B_2,\ldots,B_{r+1}$, a tensor
\[
 P\in \Sym^d(V_b^*)\otimes V_{b-2}^*
                     \otimes\bigwedge^r V_{b-1}^*.
\]
The coupling has multiplicity one, and antisymmetrizing the
first of the two repeated letters with $2,\ldots,r+1$ gives a
nonzero such coefficient.

Suppose the highest vector vanishes on products. Take two factors
$l+v\pm t z_1$ with $v=\sum_{j\ge2}v_j z_j$, and take the remaining
product to be $f+\sum_{j\ge2} z_j h_j+\cdots$, independent of $z_1$.
Then $B_1=0$, $C_{11}=-t^2f$, and $B_j=l(2v_jf+lh_j)$ for $j\ge2$.
The two occurrences of $z_1$ must now come from $C_{11}$.
Every term with $B_1$ vanishes and Pieri excludes two quadratic
factors or a factor of higher transverse degree.
For generic $f$ prime to $l$ the parentheses range independently
over $V_{b-2}$, since the $h_j$ can be chosen freely. Consequently
\begin{equation}\label{bd:collision}
            P(l^2f)(f,lg_2,\ldots,lg_{r+1})=0
\end{equation}
for all choices by density.

\topic{Two descriptions of the restriction}
The same $l$ enters twice in \eqref{bd:collision}. It specifies the
double root at which we differentiate and multiplies each of the
remaining $r$ forms. Let $X$ and $Y$ be the spaces of homogeneous
polynomials in the coordinates of $l$ of degrees
$d+1$ and $r$. For an element $P_0$ of the first two tensor factors
of $P$ write $l_i=x-t_i y$, $A=\prod_i l_i$ and $A_{ij}=A/(l_il_j)$.
Put
\[
 D_{ij}=(t_i-t_j)P_0(A)(A_{ij}),\qquad
 u_i=b^{-1}\sum_{j\ne i}D_{ij}.
\]
Then $D_{ij}=u_i-u_j$ by subtracting two products omitting one
factor. The tuple is equivariant, of sum zero and separate degrees
at most $d+1$. After homogenizing, $u_1$ belongs to the kernel of
$X\otimes\Sym^{b-1}X\to\Sym^b X$, namely $\mathbf S_{(b-1,1)}X$.
This identifies the two spaces. Indeed the $A_{ij}$ for fixed $i$
form a basis at distinct roots, and both dimensions are
$(b-1)\binom{b+d}{d}$. The first restriction in \eqref{bd:collision}
is the first derivative of $u_1-u_2$ at coincidence in $t_1$,
the Wronskian of the first two factors.

Evaluate a wedge of $r$ binary forms of degree $b-1$ at $r$
points and divide the resulting alternant by the Vandermonde.
The quotient has degree $b-r$ in each point and is symmetric.
Regarding the points as their unordered product gives
$\bigwedge^r V_{b-1}\simeq\Sym^{b-r}Y^*$. Indeed the alternants
are independent, and both dimensions are $\binom br$.
Multiplication of every form by $l$ inserts one factor
$\prod_j l(p_j)$ in the quotient, the evaluation functional at $l$.
Dually the last restriction in \eqref{bd:collision} contracts
$\Sym^{b-r}Y$ once against this functional. For $r=0$ it is the
identity on scalars.

\topic{Surjectivity on sections}
Set $E=X^*$ and $F=Y^*$. Let $K\subset\bigwedge^2 E\otimes F$
be the image of the transpose of
$(u\wedge v)\otimes h\mapsto(u'v-uv')h$. Here the affine expression
homogenizes to the binary Jacobian times $h$ up to a scalar.
Monomials give $\dim K=2d+r+1$. Taking the transpose of the two
restrictions reduces injectivity to surjectivity of
\begin{equation}\label{bd:insert}
 K\otimes\Sym^{b-2}E\otimes\Sym^{b-r-1}F
 \longrightarrow \mathbf S_{(b-1,1)}E\otimes\Sym^{b-r}F .
\end{equation}
The map symmetrizes all but one $E$-factor after skew insertion
and multiplies the $F$-factors.

Here is the pairing explicitly. Write $e_l\in E$ and $y_l\in F$
for evaluation at $l$ and $e'_l$ for its affine derivative on $X$.
The tensors $(e'_l\wedge e_l)\otimes y_l$ span $K$ by evaluation
of the Jacobian. Put $\epsilon_f=\prod_{i=3}^b e_{l_i}$ for
$f=\prod_{i=3}^b l_i$, and let $\omega_g\in\Sym^{b-r-1}F$ be the
alternant quotient for $g_2,\ldots,g_{r+1}$. The skew insertion
pairs with the derivative of $u_1-u_2$ in the first variable at
$l_1=l_2=l$. Multiplication by $y_l$ inserts the factor from
multiplying the $g_j$ by $l$. Thus the pairing of $P$ with the
image of
\[
       ((e'_l\wedge e_l)\otimes y_l)\otimes\epsilon_f\otimes\omega_g
\]
is the left side of \eqref{bd:collision} up to a nonzero scalar.
The last two factors vary independently and span by the evaluation
and alternant descriptions. This proves the asserted reduction.

On the Grassmannian of two-dimensional quotients of $E$ write
$Q$ for the universal quotient. On its product with $\mathbb P(F^*)$,
$K$ generates $\det Q\boxtimes\mathcal O(1)$, since the Wronskian
of independent forms multiplied by a nonzero form is nonzero.
Twist its exact Koszul complex by
$(\Sym^{b-2} Q\otimes\det Q)\boxtimes\mathcal O(b-r)$.
The last multiplication on sections is \eqref{bd:insert} by
Pieri. For $2\le i\le 2d+r+1$, we need vanishing in degree $i-1$
for
\[
 (\Sym^{b-2} Q\otimes(\det Q)^{1-i})\boxtimes\mathcal O(b-r-i).
\]
The shifted Grassmannian weight in the Borel--Weil--Bott formula
\cite[Ch.~4]{Weyman} is
$(b+d-i,d+1-i,d-1,d-2,\ldots,0)$.
The second entry repeats for $2\le i\le d+1$. For $d+2\le i\le b$
only cohomology in degree $d$ is possible on the Grassmannian,
and the projective factor has no higher cohomology. For
$b<i\le a+d$ the first entry repeats. This proves the required
vanishing by K\"unneth. Thus $P=0$ and the remaining polynomial
in $A,B$ vanishes as before.
\end{proof}

\begin{corollary}\label{bd:wronskian}
On $s\ge n\ge2$ roots an equivariant tuple of separate degrees at
most $n$ whose differences $u_i-u_j$ are divisible by
$(t_i-t_j)^3$ has identical entries. For $a=b=n$, $r=0$ the map
\eqref{bd:insert} is an isomorphism
$V_{2n-2}\otimes\Sym^{n-2}V_n\simeq\mathbf S_{(n-1,1)}V_n$
over $\SL_2$.
\end{corollary}
\begin{proof}
Subtract the mean and use the first restriction with $a=n,b=s,r=0$.
The derivative vanishes, so the tuple is zero. The insertion for
$s=n$ has equal dimensions by the hook formula. At $n=2$ the
Wronskian already identifies $\bigwedge^2V_2$ with $V_2$.
This one-factor vanishing also follows from
\cite[Theorem~1.3]{AFPRW}. The dimension there is $n+1$,
and $q=s-2\ge n-2$. A vanishing Wronskian of two binary
forms of the same degree implies their linear dependence in
characteristic zero, as is seen by differentiating their ratio.
\end{proof}

\topic{The surplus for a hook}
For $b>a$, write $N=a+b$. On $\lambda=(ab-k-r-2,k,2,1^r)$
the target multiplicity minus the source multiplicity is
$[q^k](1-q)D_r$, where
\begin{equation}\label{bd:hookformula}
 D_r=q^{a+\binom{r+1}2}
 \frac{[b-a][N-r-2]!}{[b][a][r]![b-r-2]![a-r-2]!}
 \quad(0\le r\le a-2),
\end{equation}
and $D_r=0$ otherwise, including for negative $r$.
For $0\le r\le a-3$ the first draft in \cite{HookDrafts},
equation~(1), gives this formula with $k$ there equal to $r+1$.
For $0\le r\le a-2$, dividing $D_r$ by its first monomial gives
$[r+1]$ times the similarly normalized fake degree of
$(b-r-2,a-r-1,1^{r+1})$, by the hook formula.
See also the first draft in \cite[Section~4]{HookDrafts}.

Indeed for $p+c=N$ the coefficient of the transverse hook in
$h_p[h_c]$ before the mixed Weyl factors is
\[
 F_r(p,c)=q^{\binom r2}
 \frac{[N-r-1]![c-1]}{[p-r-1]![c-r]![r]!}
 +q^{\binom{r+1}2}
 \frac{[N-r-2]![c+1]}{[p-r-2]![c-r-1]![r]![r+2]} .
\]
These are respectively the contributions from one quadratic and
$r$ linear terms, and from $r+2$ linear terms, by the principal
specialization formula. Columns cancel. Removing $j$ boxes while
leaving a hook removes a column from its leg, with mixed factor
$(-1)^j q^{-j}[j+1]$. The reciprocal series is
$(1+x)(1+q^{-1}x)$, so it suffices to check
\[
 F_r(b,a)-F_r(a,b)=D_r+(1+q^{-1})D_{r-1}+q^{-1}D_{r-2}.
\]
Both sides vanish for $r>a$. For $0\le r\le a$, multiply by
$q^{r+1-a-\binom{r+1}2}[r]![a-r]![b-r]!/([b-a][N-r-2]!)$.
Both sides reduce to
$[a-r][b-r]+q^{1-r}[N-r-1][r-1]$, using
$[a][b]-[N-j][j]=q^j[a-j][b-j]$ for $j=r,r+1$ on the right.

\subsection{Propagation by differentiation}
The first range below is implicit in the proof of
\cite[Lemma~2.1]{Peng}. Its stated bound is $\delta\le b-a$.
At $\delta\ge3$ the evaluation step there requires $b-s>a-2$
for $s\le\delta-1$, and the two-box case needs only $b\ge a$.
We give the argument using a plane through two factors, since this
also gives the second range. See also \cite[eq.~(4)]{Receivers},
which gives the first bound as the case of vanishing order one.

\begin{proposition}\label{bd:differential}
For $b\ge a\ge2$ the canonical map is injective on the
$\lambda$-isotypic component whenever
\[
 \delta\le b-a+2 \qquad\text{or}\qquad
 \lambda_3\le2\ \text{ and }\ \delta\le b-a+3.
\]
\end{proposition}
\begin{proof}
Induct on $\delta$ in both ranges simultaneously.
After Theorem~\ref{bd:hook} we have $b>a$ and
$r=\ell(\tau)\le a-2$ for a possible kernel, with $r+1\le b-a+2$.
Indeed the second range now requires two parts of size two.
Take a nonzero highest polynomial $\Phi$ in the kernel and
write the space of linear forms in its variables as $U\oplus Z$,
with $\dim U=2$, $\dim Z=r$. For $u\in U$, $z\in Z$ and
every form $G$ of degree $b-1$ we have
\[
                        \Phi((u+z)G)=\Phi(uG).
\]
In fact each coefficient of positive degree $p$ in $z$ vanishes
on products $G$ and has transverse degree $\delta-p$ in $G$.
Indeed the pullback $(l,G)\mapsto\Phi(lG)$ belongs to the tensor
product of the degree-$a$ polynomials on the two spaces. Project
in the second factor before extracting the coefficient in $l$.
Its isotypic projections stay in the kernel, have shapes contained
in $\lambda$ by Pieri, and have at most $\delta-p$ boxes below
two rows by column strictness. Apply induction at $(a,b-1)$.

Write $A=\prod L_j$ and put
$H_I(F)=d\Phi_A(F\prod_{j\notin I}L_j)$ for $|I|=t$ and
$\deg F=t$. We show $H_I=0$ for $1\le t\le r+1$. Varying one
factor gives $t=1$. At the next step $H_I$ kills multiples of
every $L_i$, $i\in I$. Differentiating the displayed identity
in $G$ shows that $H_I$ is independent of the $Z$-components
of all factors outside $I$.

Fix $t-2$ factors indexed by $J$ and put the remaining
$s=b-t+2\ge a$ factors in a plane projecting isomorphically
onto $U$. Write them as $x'-u_i y'$ up to scaling. For a linear
form $w$ set $T_{ij}=(u_i-u_j)H_{J\cup\{i,j\}}(w^t)$.
The identity for products omitting two factors gives
$T_{ij}+T_{jk}+T_{ki}=0$. Separate degrees are at most $a$.
At $u_i=u_j$ perturb $L_j$ to $L_i+\epsilon w$ before restricting
to the plane. For $\epsilon\ne0$ the functional kills $w^t$
by the preceding step. At coincidence it still vanishes, hence
vanishes to order at least two by symmetry. Thus $T_{ij}$ is
cubically divisible. Corollary~\ref{bd:wronskian} applied to
$s^{-1}\sum_j T_{ij}$ gives $T_{ij}=0$.

For generic factors take the plane through the two selected
factors outside $J$ and move all factors outside $I$ into it,
keeping their projections fixed. Polarization and density now
give $H_I=0$. At $t=r+1$ the complementary products form a
basis in degree $b-r-1$. Evaluation at the projective intersection
of each $r+1$ hyperplanes separates them, and their number is
$\binom b{r+1}$. Hence $d\Phi_A=0$ at every product $A$. A nonzero partial
derivative in a coefficient involving $Z$ now contradicts
induction at $(a-1,b)$ by the same Pieri and column argument.
\end{proof}

The bound in the tuple argument has a genuine endpoint.
The differences $\int_{u_j}^{u_i}\prod_{\ell=1}^s(v-u_\ell)\,dv$
have the required cubic divisibility and separate degrees at
most $s+1$, yet need not vanish.

\subsection{Four transverse boxes}
\begin{theorem}\label{bd:four}
We have $S\le T$ for $b\ge a\ge2$ whenever $\delta\le4$.
\end{theorem}
\begin{proof}
Equality at $b=a$ and Proposition~\ref{bd:differential} leave
$b=a+1$, $a\ge3$, $\tau=(3,1)$ or $(4)$. Here we calculate
multiplicities directly. Write $G(i,j)$ for the uncentred Gaussian binomial,
zero for $j$ outside $[0,i]$. Let $F_\tau$ now denote the coefficient of $s_\tau(Z)$
in the transverse alphabet $Z$ before the mixed Weyl factors in $h_p[h_c]$. Set
$A_j=G(p+c-j,p-j)$, $B=[c]$, $C=[c-1]$, $D=[c-2]$,
$X=1+q^{-1}$. Sorting factors by transverse degree gives
\begin{align*}
 F_2&=A_1 C+A_2 G(c+1,2),\\
 F_3&=A_1 D+A_2CB+A_3 G(c+2,3),\\
 F_4&=A_1[c-3]+A_2(DB+G(c,2))+A_3 C G(c+1,2)+A_4 G(c+3,4),\\
 F_{21}&=A_2CB+A_3 q[c-1][c][c+1]/[3],\\
 F_{31}&=A_2(DB+qG(c-1,2))+A_3CB^2\\
       &\qquad +A_4 q[c-1][c][c+1][c+2]/([4][2]).
\end{align*}
For example, two quadratic factors contribute their alternating
part to $F_{31}$. With one quadratic and two linear factors both
symmetries of the linear factors occur. Purely linear terms follow
by Cauchy and hook contents.

Let $\Delta$ subtract the value at $(a,a+1)$ from that at
$(a+1,a)$. Multiplying by $\prod_{z\in Z}(1-z)(1-z/q)$ and
using column cancellation gives the surplus $[q^{\lambda_2}](1-q)D_\tau$
with
\begin{align*}
 D_{31}&=\Delta(F_{31}-X(F_3+F_{21})+X^2F_2)
       =q^a[a][a+2]G(2a-3,a+1),\\
 D_4&=\Delta(F_4-XF_3+q^{-1}F_2)\\
    &=q^{a-1}\big([2a-1]G_0+(qG(a-1,2)-q^{a-4}[5])G_1\big)
       \quad(a\ge4),
\end{align*}
where $G_i=G(2a-3,a-3+i)$. To check the first simplification,
divide by $A_2(a,a+1)$ and use
$A_{j+1}/A_j=[p-j]/[p+c-j]$ and
$A_2(a+1,a)/A_2(a,a+1)=[a+1]/[a-1]$.
Substituting $[ia+j]=(1-(q^a)^i q^j)/(1-q)$ gives
$q^a[a-3][a-2][a][a+2]/([2a-1][2a-2])$.
For the second, the $A_1,A_2$ terms cancel before subtraction.
The same substitution gives
\[
 \frac{D_4}{q^{a-3}G_0}=
 \frac{[2a-2]}{[2][a-2]}(q[3][a]-[2]^2[a+2])
 +\frac{[a+2][a+3]}{[2]},
 \qquad G_1/G_0=[a]/[a-2].
\]

Center each expression at $(a(a+1)-4)/2$. The factors $[i+1]$
and $G(i,j)$ give the characters of $V_i$ and $\Sym^j V_{i-j}$.
Hence $D_{31}$ and the first term of $D_4$ have nonnegative
successive differences up to the center. The remaining character is
\[
 M\otimes(\bigwedge^2 L-V_4),\qquad
 L=V_{a-2},\qquad M=\Sym^{a-1}L .
\]
For odd $a\ge5$, $\bigwedge^2 L$ contains $V_4$.
For $a=3,4,6,8$ compute the coefficients directly by the recurrence
$G(i,j)=G(i-1,j-1)+q^jG(i-1,j)$, $G(i,0)=1$.
On $4\le k\le(a(a+1)-4)/2$ the minima of
$[q^k](1-q)D_4$ are all zero and the maxima are $0,1,16,179$.

\topic{An injection for quadratic covariants}
Suppose $a\ge10$ is even, put $d=a-2$ and let $m_j$ be the
multiplicity of $V_j$ in $M$. Since
$\bigwedge^2 L=V_2+V_6+\cdots+V_{2d-2}$, Clebsch--Gordan
leaves only two possible deficits. In $V_j(V_2+V_6-V_4)$ for
even $j$, a negative $V_4$ occurs at $j=0$ and a negative $V_0$
at $j=4$. The latter product also contains a positive $V_4$.
It therefore suffices to show
\[
 m_0\le m_4\le \dim\operatorname{Hom}_{\SL_2}(M,\bigwedge^2 L).
\]
Use the invariant symmetric form on $L$. In $\operatorname{End}L$
the copy $Y=V_4$ generated by the square of the raising operator
$E$ consists of symmetric operators. Send an invariant polynomial
$p$ to $D\mapsto Dp$ on $Y$ by infinitesimal action.
This is injective since $\mathfrak{sl}_2$ and $Y$ generate
$\mathfrak{sl}(L)$. Indeed $[[F,E^2],E^j]=-4jE^{j+1}$ gives
the highest vectors in all traceless summands. No nonconstant
homogeneous polynomial on $L$ is invariant under this algebra.

For the second inequality use $Q(f)(D)=\langle f,Df\rangle/2$
from $L$ to $Y^*$. At $f_0=x^{d-2}y^2$ it vanishes by weight,
and $dQ$ is onto. The five operators
$E^2,EH+HE,3H^2-d(d+2)I,FH+HF,F^2$ send $f_0$ to nonzero
vectors of distinct weights, the middle scalar being
$2(d^2-13d+24)$. For an equivariant polynomial $T:L\to Y$ of
degree $a-1$, put $\omega=\langle T,dQ\rangle$. Then $d\omega$
is an invariant two-form with coefficients in $M$. If $d\omega=0$,
Euler's identity gives $\omega=dP$ with $P(f)=\omega_f(f)/(a+1)$.
Near $f_0$ the components of $Q$ form part of a coordinate system,
so $P=R(Q)$ locally. Homogeneity gives
$2\sum u_i\partial_iR=(a+1)R$ near zero. The odd degree forces
the power series to vanish. Thus $P=0$ and surjectivity of $dQ$
on an open set gives $T=0$, proving the second injection.
\end{proof}

\section{Ranks on hooks and on three-row diagrams}\label{rk:section}

The two maps in this section detect different phenomena. On a hook below
the first two rows, deletion can lose a dimension even at equality. At
equal orders every multiplicity agrees, but the rank of the canonical map
still needs to be determined.

\subsection{The kernel of one deletion}

Write $V_j=\Sym^j L$ for $L=\C^2$. For a homogeneous polynomial
$\GL(L)$-module $W$ of degree $D$, let $m_W(i)$ count copies of
$\det^i\otimes V_{D-2i}$, with value zero unless $0\le 2i\le D$.
We use deletion $R$ with values in the \emph{uncapped} space $M_{n-1}$.
For large second rows deletion need not preserve the old degree bound.

\begin{theorem}\label{rk:hooks}
Let $n=k+t$, $k,t\ge2$, $\rho=(2,1^{t-2})$, $\beta=(N,\rho)$,
and let $(n(n-1)-N-t,\beta)$ be a partition. Put
$A=\Sym^k V_{t-2}$ and $j=N-k-\binom t2$.
At $(a,b)=(n-1,n)$ one has
\[
 \dim\ker(R|_{M_{n,n-1}(\beta)})
       =m_A(j)+m_{A\otimes V_{k-2}}(j-1).
\]
This dimension is at most $T-S$ except when $t=2$ and $N=n$,
where it equals one and $T=S$.
\end{theorem}

\begin{proof}
We first allow cap $k+c$, $c\ge1$. Write $u_i$ for the first
coordinate of each centered slot and $X_i$ for the remaining $t-1$
coordinates. A highest vector in the kernel has a unique expression
\begin{equation}\label{rk:multilinear}
 \sum_{|I|=t}\left(\prod_{i\notin I}u_i\right)H_I(u;X_I)
\end{equation}
with $H_I$ multilinear of transverse type $\rho$ on $I$. Indeed on
each centered $t$-set the multilinear highest vectors span
$\mathbf S_\rho H_t=\det H_t\otimes H_t$. The minors on $t-1$ columns
agree up to sign and the remaining column can be any of the $t$.
On one support both the multilinear highest space and its
centered target have dimension $t-1$ by the hook formula. Restricting $X$
to each centered $t$-set separates the supports, and
$\dim\mathbf S_\rho H_n=(t-1)\binom nt$ by Pieri. Deletion now forces
divisibility by each $u_i$ off the support.

The coefficients of $H_I$ have degree $r=N-k$ and cap $c$ in the
translation-invariant extension. Indeed changing any one scalar slot
changes all $k$ centered factors in the prefactor with nonzero slope.
The scalar cap suffices for the full cap once the remaining highest
equation, invariance under $X_i\mapsto X_i+u_i v$, holds. A shear of
this kind removes every transverse component of a direction whose
first coordinate is nonzero, and these directions are dense.

Homogenize each scalar slot to degree $c$ and put $U=V_c$.
Translation invariance selects binary highest vectors at second degree
$r$. Before this selection the permutation-equivariant arrays form
$\Sym^k U\otimes\mathbf S_\rho U$ by Cauchy. Equivalently take the
transverse highest vectors of type $\rho$ in
$\Sym^n(U\otimes(\C e_0\oplus\C^{t-1}))$ with $k$ copies of $e_0$,
the letter at an unused position.

Differentiate the shear in \eqref{rk:multilinear}. Each removed label
contributes $u_i$, enlarging the prefactor, so on the arrays we replace
a transverse letter by $e_0$. The joint kernel of these replacements is
$\mathbf S_{(k,2,1^{t-2})}U$, by taking $e_0$ first in the highest
weight conditions. Further solutions occur because the resulting
polynomial need only vanish on centered $X$.

In the derivative the hook $(2,1^{t-3})$, when present, must vanish
coefficientwise. Restrict to each centered support of size $t-1$.
The alternating component vanishes there by rank, whereas the
multilinear hook restricts injectively as above. The other component is
alternating on $t-1$ labels. Denote its oriented coefficients, with
the prefactors removed, by $G$. More explicitly, for
$J=\{j_1<\cdots<j_{t-1}\}$ the corresponding term of the
determinant component of the derivative is
\[
 \Big(\prod_{i\notin J}u_i\Big)G_J(u)
       \det(X_{j_1},\ldots,X_{j_{t-1}})
\]
after projecting the array of derivatives to its alternating
component and choosing a volume form. The tensor product of the
removed direction with this determinant contains the hook once,
so on the highest line only the first direction is needed. On the hyperplane $H=\{\sum u_i=0\}$ the alternating form
with prefactors must wedge to zero with the all-ones covector
$\epsilon$. In each component of size $t$ this says
\[
       \Big(\prod_{j\notin I}u_j\Big)(u\wedge G)_I=0 .
\]
The coordinate ring $\C[H]$ is an integral domain and no $u_j$
vanishes identically on $H$. Cancellation in this ring gives
$u\wedge G=0$ throughout $H$, including at zero coordinates.
Moreover $\iota_{\mathbf1}G=0$ for contraction by the all-ones vector.
Indeed replacing another transverse letter now sums over all
ways of adding one index to a fixed $(t-2)$-set, with the
orientation signs. This is contraction by $\mathbf1$.
For $t\ge3$ the second replacement is symmetric in the two removed
arguments and alternating in the second and a remaining argument.
The two braid words for $(13)$ act with opposite signs, so this
tensor vanishes. For $t=2$, $G$ is proportional
to $u$ on the centered open set, giving the same contraction equation.
Translation invariance extends the latter to all $u$.

Conversely these alternating arrays killed by further replacement
belong to the joint highest space $\mathbf S_{(k+1,1^{t-1})}U$.
Every such array lifts. Replace one $e_0$ by the first transverse
letter using $E_{1,0}$. The result is transverse highest of type
$\rho$, and $E_{0,i}E_{1,0}G=k\delta_{i1}G$ by the commutator,
since the transverse representation is a determinant.

Put $P=\epsilon\wedge G/n$. Evaluate the wedge equation at
$u-(\sum_j u_j)\epsilon/n$ and use translation invariance of $G$.
In the full polynomial ring $\C[u_1,\ldots,u_n]$ we obtain
\[
 \iota_{\mathbf1}P=G,\qquad
 u\wedge G=\left(\sum u_i\right)P,\qquad
 u\wedge P=\epsilon\wedge P=0 .
\]
For $j\notin I$, the component $(u\wedge G)_I$ has degree at
most $c$ in $u_j$. On the right the multiplier of $P_I$ has
degree one in $u_j$. Hence the cap off $I$ drops to $c-1$.
Conversely contraction recovers every solution from a
translation-invariant alternating array $P$ with these
caps and the two zero wedges. Indeed contraction of $u\wedge P=0$
gives $u\wedge G=(\sum u_i)P$, and the lift $E_{1,0}G/k$ commutes
with the binary highest weight condition. Homogenizing, the additional summand is
the kernel $\mathcal P_c$ of
\begin{equation}\label{rk:exterior}
 \bigwedge^t V_c\otimes\Sym^k V_{c-1}
 \longrightarrow
 \bigwedge^{t+1} V_c\otimes\Sym^{k-1} V_{c-1}\otimes L^* .
\end{equation}
For each linear form in $L$ multiply one symmetric factor by it
and move that factor to the wedge, summing over all choices.
The two basis letters give the two wedges above. Thus the kernel of
deletion has dimension
$m_{\mathbf S_{(k,2,1^{t-2})}V_c}(r)+m_{\mathcal P_c}(r)$,
with the two middles taken separately.

At $c=t-1$ the target of \eqref{rk:exterior} vanishes. Removing
$\det V_{t-1}$ shifts the second degree by $\binom t2$ and leaves
$A$ in the exterior term and $\mathbf S_{(k-1,1)}V_{t-1}$ in the other.
Writing $[h]_q=(1-q^h)/(1-q)$ and $G_q(d,e)$ for the Gaussian binomial,
the latter has character at $(1,q)$
\[
 [t]_qG_q(n-2,k-1)-G_q(n-1,k)
   =q[k-1]_qG_q(n-2,k)
\]
by Pieri and the product formula. This proves the kernel formula.

By \eqref{bd:hookformula}, $T-S=m_{A\otimes B}(j)$ with
$B=\Sym^{k-1}V_n$. For $t=2$, $A$ is trivial and the kernel has
dimension one at $j=0,1$ only. The top two weight counts of $B$
are both one, giving precisely the stated exception.

Let $t\ge3$. A summand $V_p$ of $A$ starting at
$z=(k(t-2)-p)/2$ contributes to the kernel at each degree from $z$
to $z+1+\min(p,k-2)$. By Clebsch--Gordan the top summand $V_D$ of
$B$, $D=(k-1)n$, covers this interval except possibly its last point
when $p\le k-2$. For $k\ge3$ the first three weights of $B$ have
counts $1,1,2$. The copy of $V_{D-4}$ starting at two covers the
missing point for $1\le p\le k-2$.

For $p=0$ the missing degree is $k(t-2)/2+1$. Each positive $p$
is then even and supplies this degree from $V_{D-4}$ at offset
$p/2-1\le D-4$, distinct from the point just used.
There are enough such copies. In the $k$ by $t-2$ rectangle,
decreasing the last longest row maps the middle level to the preceding
one with fibres of size at most two. To reverse it one can increase
a longest row or one shorter by one, allowing zero rows. Thus the
middle first difference is at most the preceding weight count.
Finally if $k=2$, a trivial summand in $\Sym^2V_{t-2}$ requires
even $t\ge4$ and occurs once, together with $V_4$. Its missing
degree comes from $V_4\otimes V_n$ at offset three, still unused.
\end{proof}

At cap $n$ the same formula applies with $c=t$. Here
\eqref{rk:exterior} is onto. In the monomial bases the two
multiplications send $w_i$ to $v_i,v_{i+1}$ respectively.
In the dual map the components missing $v_0$ and $v_t$ are,
up to nonzero scalars, $w_0^*A'$ and $w_{t-1}^*B'$ for the two
input polynomials $A',B'$. Both vanish only for zero input.
Subtracting the characters gives
\[
 \operatorname{ch}\mathcal P_t(1,q)
 =q^{\binom t2}\bigl([t+1]_qG_q(n-1,k)
           -q^{t-1}(1+q)G_q(n-2,k-1)\bigr).
\]
The difference of the two kernel dimensions is the rank on the
larger kernel of extraction of degree $n$ in one slot, by symmetry.

\subsection{The canonical map at a square}

The next test couples the third derivatives obtained by marking
different factors of the same binary form.

The case $n=5$ follows also from \cite[Theorem~6(b)]{CIM}.
For $N\le n$ the result is contained in the bound proposed
in \cite[Theorem~1]{Tangent}, with $p=N+3$ and $t=3$.

\begin{theorem}[Computer-assisted]\label{rk:square}
For $n\ge3$ let $(n^2-N-3,N,3)$ be a partition. The canonical
Foulkes--Howe map at $(n,n)$ is injective on this isotypic
component if $N\le n+5$ or $n\le8$.
\end{theorem}

\begin{proof}
Use binary letters $x,y$ and a third letter $z$. A highest vector in
the kernel is a degree-$n$ polynomial on forms vanishing on all
products of linear forms. On $A+zB+z^2C+z^3D+\cdots$ it has the form
\[
 P_A(D)+Q_A(C,B)+R_A(B,B,B)
\]
by the third weight, with $P,Q,R$ multilinear in their displayed
arguments and $R$ symmetric. Write $A=\prod_{h=1}^n L_h$ with
$L_h=x-u_hy$ and use subscripts for omissions. On replacing $L_h$
by $L_h+v_hz$ we have $B=\sum v_h A_h$,
$C=\sum_{i<j}v_iv_j A_{ij}$ and similarly for $D$.

Mark $k$ and, for distinct $i,j$ different from $k$, set
\[
 D_{ij;k}=P_A(A_{ijk})+Q_A(A_{ij},A_k),\qquad
 T_{ij;k}=(u_i-u_j)D_{ij;k}.
\]
The degree of $T$ is $N+1$ by the second weight, with separate bounds
$n-1$ at $k$ and $n$ elsewhere. The cyclic sum over three free labels
is zero since $(u_i-u_j)y A_{ijk}=A_{ik}-A_{jk}$, and similarly
for $A_{ij}$. At $u_i=u_j$ take $v_i=-v_j=t$, $v_k=1$ and the
others zero. The coefficient of $-t^2$ is $D_{ij;k}$. Symmetry
therefore gives $(u_i-u_j)^3\mid T_{ij;k}$.

For a binary directional derivative $\partial$ the highest equations
give $P_A(\partial G)+Q_A(G,\partial A)=0$. Indeed substitute
$(x,y)+\epsilon z(\partial x,\partial y)$ into $A+z^2G$ and take
the first variation. For $G=A_{ij}$ and $\zeta_h=\partial L_h$ this is
\begin{equation}\label{rk:marked}
 \sum_{k\ne i,j}\zeta_k D_{ij;k}
       =-\zeta_i Q_A(G,A_i)-\zeta_j Q_A(G,A_j).
\end{equation}
Take $\zeta_h=u_h-(u_i+u_j)/2$. The right side becomes
$-(u_i-u_j)^2Q_A(G,yG)/2$. Taking just $v_i=-v_j=1$ in the
split evaluation shows $Q_A(G,yG)=(u_i-u_j)^2R_A(yG,yG,yG)$.
Divide \eqref{rk:marked} by $(u_i-u_j)^2$ and set $u_i=u_j=l$.
This gives the simultaneous test
\begin{equation}\label{rk:test}
 \sum_{k\ne i,j}(u_k-l)C_{ij;k}(l)=0,\qquad
 C_{ij;k}(l)=\left.\frac{T_{ij;k}}{(u_i-u_j)^3}\right|_{u_i=u_j=l}.
\end{equation}
It suffices to force $T=0$. Then varying $\zeta$ in
\eqref{rk:marked} gives $Q_A(A_{ij},A_i)=0$ at distinct roots.
For fixed $i$ the $A_{ij}$ form a basis by evaluation at the other
roots, as do the $A_i$ in degree $n-1$. Hence $Q=0$. Fixing $i,j$
and varying $k$ gives $P=0$, and arbitrary $B$ then gives $R=0$.
Homogeneity and density remove the restrictions on $A$.

\topic{An integral for all the differences}
Put $r=N+1-n$ and fix the power $h$ of the marked variable.
With $X$ the $s=n-1$ free roots, the coefficient of $u_k^h$ in
$T_{ij;k}$ can be written
\begin{equation}\label{rk:integral}
 \int_{u_j}^{u_i} W(v)F_h(v;X)\,dv,\qquad W(v)=\prod_{x'\in X}(v-x'),
\end{equation}
where $F_h$ is symmetric in $X$ and homogeneous of degree $r-h$.
To see this, the cyclic identity writes the coefficient as $f_i-f_j$
by averaging over the second index. Equivariance gives
$f_i=f(u_i;X)$ for a polynomial with symmetric coefficients in $X$.
Indeed the elementary symmetric functions omitting $u_i$ can be
expressed in $u_i$ and the full elementary symmetric functions.
The divided difference at $u_i=u_j$ vanishes, so $f'(u_i;X)$,
where the prime acts on the first argument, is divisible by
$W'(u_i)$ as a polynomial in $X$. Each $u_i-u_j$ with $j\ne i$
divides the derivative, and these are pairwise nonassociate primes. The quotient is again equivariant.
Choose a homogeneous $g(v;X)$ with symmetric coefficients taking
these quotient values. Then $(f-Wg)'$ vanishes at each $u_i$ and
is divisible by $W$. Taking $F_h=(f-Wg)'/W$ proves
\eqref{rk:integral}. In particular $h>r$ gives zero, settling every $r<0$.

\topic{Seven fixed offsets}
Suppose $0\le r\le6$ and $n\ge r+3$. In this range $F_h$ is
unique. Two primitives agree up to a common constant at all roots
and both have zero derivative there. Their difference after
subtracting that constant is $W^2k$. Hence the change in $F_h$
is $2W'k+Wk'$, of degree at least $n-2>r$ unless $k=0$.
Use columns indexed by
$(h,t,\mu)$ for the terms $u_k^h v^t m_\mu(X)$ of
\eqref{rk:integral}, with $h+t+|\mu|=r$ and $m_\mu$ monomial
symmetric. We impose the degree bound and \eqref{rk:test}.

It suffices to check the degree at the first endpoint. The other
endpoint follows by antisymmetry and each remaining free variable
has degree at most $1+r<n$. For the first endpoint put $X'=X\setminus\{u_i\}$.
In the coefficient of $u_i^{n+j}$, $1\le j\le r-h$, only the
upper limit contributes. Up to the common sign this coefficient is
\[
 \sum_b\frac{(-1)^p e_p(X')m_{\mu-b}(X')}
 {(n+j-b-1)(n+j-b)},\qquad p=t+b-j.
\]
Here $b$ runs over zero and the distinct parts of $\mu$, with zero
meaning no deletion, and $e_p=0$ for $p<0$. This follows by
integrating $v^{s-1-p+t}(v-u_i)$ and multiplying by $u_i^b$.
Take one row per monomial type of size $r-h-j$ and clear by
$\prod_{q=j-(r-h)-1}^{j}(n+q)$. All factors are positive.

On the diagonal, substitution $v=u_j+(u_i-u_j)w$ in
\eqref{rk:integral} gives the factor $\int_0^1 w(w-1)\,dw=-1/6$.
In \eqref{rk:test} the remaining root differences combine into the
common factor $\prod_{i'\ne i,j}(l-u_{i'})$ up to sign.
After cancellation take coefficients in
\[
 \sum_{k\ne i,j}\sum_{h=0}^r
 u_k^h F_h(l;l,l,(u_{i'})_{i'\ne i,j,k}).
\]
For the monomial with exponent $d$ on $l$ and type $\nu$ on the
others, choose the marked label of exponent $h$ in $\nu$ including
zeros, then distribute $d-t$ over the two copies of $l$ in order.
The number of choices for a zero mark is $n-2-\ell(\nu)$.
All partition lengths fit since $n-3\ge r$.

The rows are indexed by $(h,j,\nu)$ with $j>0$ and $|\nu|=r-h-j$,
and by $(d,\nu)$ with $|\nu|=r-d$. Thus the matrix is square.
The sum of the row degree bounds ($r-h$ for a cleared row,
one for a diagonal row) bounds the determinant degree by $D$.
The program \texttt{square\_check.py} \cite{Checks} evaluates it at
$n=r+3,\ldots,r+3+D$ by integer elimination with exact divisions.
\[
\begin{array}{c|rrrrrrr}
 r&0&1&2&3&4&5&6\\ \hline
 \text{size}&1&3&7&14&26&45&75\\
 D&1&3&9&24&57&124&249\\
 \text{degree}&1&2&7&20&50&112&230
\end{array}
\]
In every column the initial value is nonzero, and every nonzero
forward difference at the initial point has its sign. These are the
coefficients in the basis $\binom{n-r-3}{i}$, so the determinant
never vanishes in the indicated range.

\topic{Small orders}
For $3\le n\le8$ we check every
$3\le N\le\lfloor(n^2-3)/2\rfloor$ directly. For each marked
power $0\le h<n$ use exponent multisets of size $n-1$, sum
$N+1-h$ and entries in $[0,n]$ on the free roots. In $f_i$ choose
the exponent $a'$ of $u_i$, symmetrizing the rest. Omit the smallest
distinct choice since the sum over choices is symmetric and disappears
in $f_i-f_j$. This spans all equivariant differences.

For each remaining choice $b'$ on $u_j$ the first and third Taylor
coefficients in $u_i-l$ at $u_j=l$ have multipliers
$a'-b'$ and $\binom{a'}3-\binom{b'}3$ on the residual exponent
multiset. Total degree determines the power of $l$.
Eliminate the first coefficients separately at each $h$, then test
\eqref{rk:test} on the remaining columns. In the third coefficient
append $h+1$ or $h$ with opposite signs, multiplying by the
multiplicity of the appended exponent in the new multiset.
Elimination modulo the prime $1000003$ gives full column rank for
the combined tests, hence also over $\mathbb Q$. This finishes the
proof since $n<r+3$ with $r\le6$ implies $n\le8$.
\end{proof}

\begin{corollary}[Computer-assisted]\label{rk:propagate}
For $b\ge a\ge2$ the canonical map is injective in type $\lambda$
if $\sum_{i\ge3}\lambda_i\le b-a+3$ and either $\lambda_2\le a+5$
or $a\le8$.
\end{corollary}
\begin{proof}
By the differential argument of Proposition~\ref{bd:differential} only equality
in the transverse bound with $\lambda_3\ge3$ needs attention.
At $a=b$ this is Theorem~\ref{rk:square} or a zero source.
For $b>a$ repeat the induction on transverse size. Removing a linear
factor of positive transverse degree reduces that size by at least one
and cannot increase the second row, by Pieri. The plane tests use at
most $\ell(\lambda)-1\le b-a+2$ selected factors since
$\lambda_3\ge3$, leaving at least $a$ roots in each tuple test.
After interpolation the derivative has transverse size at most
$b-a+2$, within the original bound at $(a-1,b)$, where no
second-row restriction is needed. For $a=2$ the source with three
rows is zero.
\end{proof}

\section{Mixed differences of the two degrees}\label{md:section}

Instead of comparing two multiplicities directly, one can ask how much
each increases when both degree bounds are relaxed. Fix a nonempty
partition $\beta$ of size $t$. Write
\[
 m(d,c)=[s_{(dc-t,\beta)}]h_d[h_c],\qquad
 v(d,c)=m(d,c)-m(d-1,c)-m(d,c-1)+m(d-1,c-1).
\]
Set $m=0$ on the axes and for nondominant shapes.

\begin{proposition}\label{md:flags}
For $d,c\ge1$ we have $v(d,c)\ge0$. For $\lambda=(ab-t,\beta)$,
\begin{equation}\label{md:sum}
 T-S=\sum_{d=1}^a\sum_{c=a+1}^b\big(v(c,d)-v(d,c)\big).
\end{equation}
\end{proposition}
\begin{proof}
Take $n\ge\max(d,c)$ large enough to realize the weight
$(n^2-t,\beta)$ in the ambient polynomial ring. In the highest weight
space of $\Sym^n(\Sym^n V)$ at this weight impose two conditions.
At least $n-d$ of the slot monomials must be pure powers of the first
letter $X$, and each slot must contain at least $n-c$ copies of $X$.
On orbit sums the two conditions select subsets of the same basis
of the ambient weight space. Their intersection in the highest space
has dimension $m(d,c)$. Indeed, remove $n-c$ copies of $X$ in each
slot and divide in the outer symmetric algebra by $(X^c)^{n-d}$.
The inverse operations are injective and intertwine raising operators
since these kill the inserted powers. An illegal residual weight
has no highest vector. The same argument on an axis gives zero since
$\beta$ is nonempty. Inside this intersection, quotient by the sum
of the two spaces obtained by tightening one condition. Their intersection
tightens both, so the quotient has dimension $v(d,c)$. Summing $v$
over the two rectangles and canceling their common square gives
\eqref{md:sum}.
\end{proof}

\topic{Two ideals in the same ring}
For $b=a+1=n$ we can also see the two conditions by duality.
For a space $W$ of transverse letters put
\[
 Q_{d,c}=\left(\left(\bigoplus_{j=0}^c\Sym^j W\right)^{\otimes d}
          \right)^{\mathfrak S_d}\bigg/\Big(\sum_i u_i:u\in W\Big).
\]
Here $u_i$ denotes $u$ in slot $i$. Truncate multiplication in each
slot above degree $c$. The Fischer pairing makes multiplication by
$\sum_i u_i$ adjoint to simultaneous directional differentiation.
Thus the multiplicity of type $\beta$ in the quotient is
$m(d,c)$, by the centered description in Section~\ref{sec:center}
with dual letters.

In $Q_{n,n}$ let $I$ be the ideal generated by $\sum_i u_i^n$
for $u\in W$, and let $J$ be spanned by symmetrizations with every
slot occupied. Then
\[
 Q_{n,n}/I=Q_{n,n-1},\qquad Q_{n,n}/J=Q_{n-1,n}.
\]
Indeed a list with a full slot is obtained by polarizing the product
of a power sum with a list having a vacancy. Only the vacancies can
receive $u^n$. Setting the last slot to zero kills the fully occupied
lists and otherwise gives nonzero multiples of the shortened lists.
Both operations map the sum generators onto the new sum generators,
so the kernel descriptions pass to the quotient. Consequently
$T-S$ is the multiplicity in $J$ minus that in $I$. This identity
does not give a map of full rank between the ideals. The two
exceptions of Theorem~\ref{thm:rank} already obstruct the attempt
to deduce the dimension comparison from deletion alone.

We compare the two terms at a single pair $(a,b)$. If $\beta_1<b$,
then $v(a,b)=0$, since in the ambient weight space a slot with $b$
transverse letters contributes a factor $h_b$, which Pieri's rule
excludes from the transverse type $\beta$. The next results allow the first part to grow.

\begin{proposition}\label{md:first}
Let $3\le a<b$ and $t+\beta_1\le(a-1)(b-1)$. Then
$v(b,a)\ge v(a,b)$ for $t\le 2a+b-3$ and also for
$t=2a+b-2+u$, $u\ge0$, when $\ell(\beta)>u+3$.
For $t<a+b-1$ both terms vanish. At $t=a+b-1$ their
difference is one for $\beta=(b-1,a)$ and zero otherwise.
\end{proposition}

\begin{proposal}[Mixed differences, preliminary]\label{md:interval}
Fix $0<c<15/28$. For all sufficiently large $a$, every $b>a$ and
every nonempty $\beta$,
\[
           |\beta|\le 2a+b-2+ca\quad\Longrightarrow\quad
           v(b,a)\ge v(a,b).
\]
\end{proposal}

The argument for proposed result~\ref{md:interval} below uses a simultaneous
interpolation and a multiplicity count whose independent verification
is pending. The restriction to a single pair matters. Take $a$ large
and even, $b=a+1$ and $\beta=(a+1,a+1,a-2)$. The bound includes
$t=3a$ at $(a,b)$. At $(a/2,b)$ the upper limit is
$2a-1+ca/2<3a$, although the partition there is legal. Thus the
theorem alone does not control all summands of \eqref{md:sum}.

\subsection{Marking a full slot}
Write $W$ for the transverse alphabet, $h_i=h_i[W]$ with $h_i=0$
for $i<0$, and put $\mathcal E=\sum_{i\ge0}(-1)^i e_i[W]$.
For any graded character $F$ use $(F)_r$ for its part of degree $r$.
The Weyl factors between $X$ and $W$, after setting $X=1$, give
\[
 m(d,c)=[s_\beta]\,\mathcal E\,h_d[1+h_1+\cdots+h_c]
 \qquad(t+\beta_1\le dc).
\]
Indeed the missing exponent of $X$ is fixed by homogeneity.
Consequently on the four legal faces defining $v(d,c)$ the two
subtractions leave symmetric lists of $d$ positive degrees at most
$c$, with at least one degree $c$, multiplied by $\mathcal E$.

Mark one slot of degree $c$ and first allow all other positive degrees.
The resulting character before multiplication by $\mathcal E$ is
$h_c h_{d-1}[\sum_{p\ge1}h_p]$. We need the following reason why the
alternating factor preserves positivity here.

\begin{lemma}\label{md:floor}
Let $U_{p,j}=h_j[\sum_{i\ge p}h_i]$. For $p=1$, $j\ge2$,
$\mathcal E U_{1,j}$ is the character of the quotient by the sums
of corresponding variables across slots. For $p=2$ the same conclusion
holds for
\[
                    C_{s,j}=(\mathcal E U_{2,j})_{s+j}
                    \qquad(s>\dim W).
\]
\end{lemma}
\begin{proof}
Use the Koszul complex on those sums, counting exterior letters in
the degree \cite{Eisenbud}. Before taking symmetric invariants the
module is the product of ideals $I_i$ of terms of degree at least $p$
in slot $i$ in the polynomial ring $R$. Resolve this product to the
right by $R$ followed by the alternating complex with terms
$\bigoplus_{|A|=l} R/(\sum_{i\in A}I_i)$ in position $l$.
On each monomial this is the augmented simplex on the slots below
degree $p$. Every term except the last has a free slot, hence is
free over the sums by a linear change of variables. Thus in positive
index $q$ the homology equals that of the last term in index $q+j$.
After invariants the last term is $\bigwedge^j(\bigoplus_{i<p}\Sym^i W)$
by the orientation of the simplex. This vanishes for $p=1$, $j\ge2$.
For $p=2$ the total degree at the last term is at most $j+\dim W$.
The assertion for $j=0$ in the second case is immediate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{md:first}]
For $s=t-a-b+1$ the marked difference, including the exterior factor, is
\begin{equation}\label{md:marked}
 \sum_{j=0}^{b-1}D_j C_{s,j},\qquad
 D_j=h_a h_{b-1-j}-h_b h_{a-1-j}.
\end{equation}
Here $j$ counts the other slots of degree at least two. The whole
difference is Schur positive in every dimension. On the marked
factor and the group of singleton slots, with auxiliary alphabets
$P,Y$, apply
\[
 (P\cdot\partial_Y)^{b-a}:
 \Sym^a W\otimes\Sym^{b-1-j}W
 \longrightarrow \Sym^b W\otimes\Sym^{a-1-j}W .
\]
This is onto by the $\mathfrak{sl}_2$ strings on the two alphabets.
The weights before and after are $1+j-(b-a)$ and $1+j+(b-a)$,
and the former has smaller absolute value. A negative exponent
on the right means the zero space. This transfer commutes with
the sums on unmarked slots. In the symmetric algebra on words their
singleton terms differentiate in $Y$ with quadratic coefficients,
and the other terms involve neither $P$ nor $Y$. Since $b-1>a-1\ge2$,
the transfer is onto on the quotients of Lemma~\ref{md:floor}
with $p=1$.

A second slot reaching the cap requires $t\ge2a+b-2$. Below this
degree the marked formula is exact. At $s<0$ there are no lists,
and at $s=0$ Pieri's rule gives $D_0=s_{(b-1,a)}$.
At degree $2a+b-2+u-i$, any correction has two slots of degree
at least $a$ and at most $u-i$ other nonsingletons in the
$b$-slot orientation. Interchanging the two orders tightens the
bound by $b-a$. Even after distinguishing all these slots the
singletons add only one row. Multiplication by $e_i$ raises length
by at most $i$, giving the bound $u+3$.
\end{proof}

\subsection{The second full slot}
Compare the exterior-square correction for the ordinary adjacent
difference in \cite[Section~1]{Corrections}. Here the mixed difference
requires corrections on four faces.
Set $g=b-a$, $t=2a+b-2+u$, $0\le u\le a-2$, $s=a-1+u$.
Keep joint legality $t+\beta_1\le(a-1)(b-1)$ and take
$a\ge5$. By Proposition~\ref{md:first} we may work in dimension
$d=\ell(\beta)\le u+3<s$. Every term in \eqref{md:marked} is now
Schur positive by Pieri and Lemma~\ref{md:floor}.

Write $O_{j,k}=(\mathcal E U_{1,j})_{j+k}$ and set it to zero
for $k<0$. To recover the true difference subtract
\begin{equation}\label{md:loss}
 L(a,b,u)-L(b,a,u-g),\qquad
 L(a,b,u)=e_2[h_a]O_{b-2,u}
       +\sum_{i=1}^u h_a h_{a+i} O_{b-2,u-i}.
\end{equation}
Indeed no third slot reaches the cap. At equality of the two degrees
we lose the alternating part on the pair, and at a larger second
degree we lose the whole list.

\begin{lemma}\label{md:third}
Under these assumptions $v(b,a)\ge v(a,b)$ if $\beta_2+u\le a-3$.
\end{lemma}
\begin{proof}
Set $W=1+Z$ and extract the coefficient of $s_{(\beta_2,\ldots)}$
after dividing by $H=\sum_{p\ge0}h_p[Z]$, by the same Weyl
argument. Work modulo the ideal of shapes with first part larger
than $w=\beta_2$. Put $H_0,H_1$ for the even and odd parts of $H$ and
\[
 B(q)=\prod_{\substack{i\ge1,\ 0\le p\le i+1\\
                  (i,p)\ne(1,0),(1,1)}}
             \sum_{m\ge0}q^{im}h_m[h_p[Z]],\qquad B_k=[q^k]B(q).
\]
Here $q$ records excess over the minimum slot degree.
If $j\ge w+k$, then $O_{j,k}(1+Z)=H B_k$ in this quotient.
Indeed pure $Z$ singletons number at most $w$ by Pieri,
and at most $k$ slots have higher degree. Pure first-letter
singletons fill the rest. The Euler factor $(1-q)/\sum_{m\ge0}q^m h_m[Z]$
cancels precisely the two omitted generators. Since $h_a[1+Z]=H$
and $e_2[H]/H=H_1$ by the second Adams operation, the extracted
net loss is the indicated Schur coefficient in
\begin{equation}\label{md:binary}
 [q^u](q+\cdots+q^g) B(q) H(H_0+q^{-1}H_1).
\end{equation}

We claim, in the Schur order, for $k\ge0$,
\[
 C_{j+k,j}(1+Z)\succeq
 B_k\!\!\sum_{n+m\le j-k-2}h_n[h_2[Z]]h_m[Z]
\]
whenever the left hand side is the quotient character.
Take $D=j-n-m$ slots with ideal $(x_i,Z_i^2)$ at slot $i$,
where $x$ is the first letter and $Z_i^2$ denotes all products of
two transverse letters. In degree $D+k\le2D-2$ the symmetric
product of these ideals has centered image $B_k$. Indeed in the
simplex argument of Lemma~\ref{md:floor}, the last term after
invariants is $\bigwedge^D(1+Z)$ of minimum degree $D-1$.
Even the kernel of the map from the quotient by sums to the
centered polynomial ring comes from homology in index $D$ on
this term, by applying the same shift to $R/\prod I_i$ in index
one. All obstructions thus have degree at least $2D-1$.
The Euler calculation above now excludes pure $Z$ singletons.

Lift the image equivariantly and multiply by $\prod_{i=1}^D x_i$,
which is nonzero on centered slots as $D\ge2$. Adjoin $n$ pure
$Z$ quadratics and $m$ terms of type $xZ$ in separate slots and
symmetrize. To test a relation take a term with maximal $n+m$.
Scale that many slots independently, compensating their sum in
one remaining slot. Extract degree two in each scaled slot and
the prescribed $Z$ degrees two and one. Every slot has minimum
degree two, so compensation contributes only its constant term.
The original $D$ slots have only pure $x^2$ in degree two. Thus
the extraction recovers the selected tensor up to a nonzero
constant, proving joint independence.

For $n+m\le w$ the displayed sum contains $HH_0$ modulo our ideal.
Indeed at a pair $(N-l,l)$ with $N-l\le w$, Pieri gives as many
copies in $HH_0$ as even integers in $[l,N-l]$. Use one for each
$l\le n\le\lfloor(N-(l\bmod2))/2\rfloor$, $m=N-2n$.
In $h_n[h_2]$ take the even pair with second row $l-(l\bmod2)$,
then add the required horizontal strip. This uses
$h_n[h_2]=\sum_{\alpha\vdash n}s_{2\alpha}$ \cite{Mac}.

Finally, $D_j(1+Z)/H=\sum_{r<p\le r+g,\,p\ge0}h_p[Z]$
with $r=a-1-j$. Retain $p=0,1$, writing $m'=p-r$.
Then $1\le m'\le g$, $k=s-j=u+p-m'$ and $j-k\ge w+2$.
A negative $k$ contributes zero. The preceding bound and
$h_1[Z]H_0\succeq H_1$ give all of \eqref{md:binary}.
\end{proof}

\subsection{Restricting sparse monomials to a plane}
A list of slot degrees is called a profile. To compare the multiplicities
lost in \eqref{md:loss} with those in a single term of \eqref{md:marked}
we need many profiles to survive the quotient \emph{together}. This quotient is by the linear sums
times the product ideal, and need not coincide with the image of
the ideal on the centered subspace. Independence after restriction
to that subspace is sufficient. For a different criterion involving
the repeated maximum of a profile see \cite[Section~2]{Profiles}.

\begin{lemma}\label{md:planes}
Let $n=j-d>0$, $m\ge1$, $s=j+K>d$. In $C_{s,j}$ the profiles of
degree $2j+K$ with at most $m$ slots above degree two, all such slots
of degree at least four, survive independently if either
\[
 (j\ge m+2d\ \text{and}\ j\ge K+d-1)
 \qquad\text{or}\qquad n\ge\lceil j/4\rceil+4m-1 .
\]
\end{lemma}
\begin{proof}
If a sum $F$ of such polynomials vanishes when the columns sum to
zero, take a generic $d\times j$ matrix $X$ and consider
\[
 P(z)=F(z_1X_1,\ldots,z_jX_j)/\prod z_i^2.
\]
It vanishes on the generic $n$-plane $\ker X$. Its monomials have
degree $K$, support of size at most $m$ and positive exponents at
least two. We prove injectivity of restriction on this monomial
space. Then every multidegree component vanishes at generic $X$,
which suffices by Lemma~\ref{md:floor}. It is enough to exhibit one
plane since full rank is open.

Fix distinct nodes $t_1,\ldots,t_j$ and choose a support $S$ of
maximal size $\ell$ with nonzero coefficient in $P$. We may suppose
$\ell>0$. Polarize $P$ to a symmetric $K$-linear form.

Under the first condition take the plane of evaluations of polynomials
of degree $<n$. Partition the complement of $S$ into $A,B$ with
\[
 K-2\ell\le |A|\le n-2\ell+1,\qquad |B|\le n-1 .
\]
This is possible since $\max(K-2\ell,d-\ell+1)\le n-2\ell+1$.
For the first $\ell$ arguments use the tensor of evaluations of
\[
 \prod_{i<h}(T_i-T_h)^2\prod_{i=1}^{\ell}\prod_{a'\in A}(T_i-t_{a'}),
\]
of degree $<n$ in each variable. Use the evaluation of any $Q$
of degree $<n$ vanishing on $B$ in all remaining arguments.
The first $\ell$ indices are distinct and avoid $A$. Each must recur
since all positive exponents are at least two, so all avoid $B$.
The tensor is constant and nonzero on permutations of $S$.
Dividing out this constant and $\prod_{i\in S}Q(t_i)$ gives a
polynomial of degree $K-2\ell$ in the $Q(t_i)$, independent of the
split. Its coefficients are the original ones on $S$ multiplied by
positive combinatorial factors. It vanishes for every such $Q$,
by density. This holds for every split of these sizes.
Fix $B'$ of size $|B|-1$ and take $B=B'\cup\{i\}$ in turn
for each $i$ outside $S\cup B'$. In the space of $Q$ vanishing
on $B'$ the equations $Q(t_i)=0$ give $|A|+1>K-2\ell$
distinct hyperplanes of vanishing, by Vandermonde independence.
Their linear equations divide the polynomial in the coefficients
of $Q$, so it vanishes throughout the larger space. Iterate until
all values on $S$ are free, a contradiction.

For the second condition put $H=\lceil j/4\rceil$,
$A=[0,H-1]$, $B=\{0,H,2H,3H\}$, using integer intervals. Take a
plane containing the evaluations of all powers with exponents in
\[
             (A+[0,2m-2])\cup(B+[0,m-1]).
\]
There are at most $H+4m-1$ such powers since the first interval
contains $[0,m-1]$ and misses at most one point of $H+[0,m-1]$.
Order $S=(s_1,\ldots,s_\ell)$. Use in the first $2\ell$ arguments
the evaluations of
\[
 \prod_{i<h}(T_i-T_h)\prod_{i\ne h}(T_i-U_h)
                 \prod_{i=1}^{\ell} Q_i(T_i,U_i),
\]
where $Q_i$ has exponents in $A\times B$ and on the diagonal equals
the Lagrange polynomial of $t_{s_i}$ on all nodes. This is possible
since $A+B$ contains $[0,j-1]$. The indicated powers suffice.
Maximal support forces each $U_h$ index to be among the distinct
$T$ indices, hence equal to the $T_h$ index. The last factors now
prescribe exactly the ordered support $S$. Fill the remaining arguments
with any one vector of the plane. Its values on $S$ are arbitrary
by Vandermonde, so the monomials with each exponent reduced by two
are independent. This again contradicts our choice of $S$.
\end{proof}

\subsection{Comparison beyond the second full slot}
\begin{proof}[Argument for proposed result~\ref{md:interval}]
For large $a$, $2t\le(a-1)(b-1)$ throughout the range, as is seen
first at $b=a+1$. By Proposition~\ref{md:first} and
Lemma~\ref{md:third} suppose $0\le u\le ca$, $\beta_2\ge a-u-2$
and $d=\ell(\beta)\le u+3$. It suffices to bound the coefficient
of $s_\beta$ in
\begin{equation}\label{md:major}
 \sum_{i,\pi} h_a h_{a+i} h_{b-2-l} R_\pi,\qquad
 R_\pi=\prod_{p\ge2}h_{m_p}[h_p],\qquad
 l=\sum m_p,\qquad i+\sum(p-1)m_p=u
\end{equation}
by that in \eqref{md:marked}. Here $i,m_p\ge0$, and $\pi$ has
$m_p$ parts $p$. Indeed we have dropped the effective reverse loss,
forgotten antisymmetry and taken the other slots before the quotient.
Only $d\le l+3$ contributes by Pieri. We use a single index $j$ in
\eqref{md:marked}. The large number of choices for a few extra slot
degrees will compensate for any repeated use of the same profile.

\topic{Separating an even diagram}
Set
\[
 \begin{gathered}
 \epsilon=(15/28-c)/1000,\quad A=\lceil\epsilon a\rceil,\quad
 p_*=\lceil2/\epsilon\rceil,\quad M=\lceil(\log a)^2\rceil,\\
 r=4A,\qquad j=a-1-r,\qquad K=u+r,\qquad Q=r+1+A .
 \end{gathered}
\]
All implicit constants may depend on $c$. Write $H_v'=h_v[h_2]$.
For $v=m_2$ we have
\[
 H_v'\preceq\sum_{\gamma}s_{2\gamma}H_{v-h}',\qquad h=|\gamma|,
 \qquad v-h\le A/(2p_*),
\]
using at most $\exp(O(\log^2 a))$ diagrams $\gamma$, each with
$O(\log a)$ distinct positive parts. Indeed in each $s_{2\delta}$
of $H_v'$ round the parts of $\delta$ down to the sequence starting
at one with successor $\lfloor q/(1-\epsilon/(2p_*))\rfloor+1$.
The possible multiplicities of these widths give the stated count.
Any Littlewood--Richardson tableau on $\delta/\gamma$ doubles
column by column to one on $2\delta/2\gamma$ with even content.
Such a tableau exists by numbering each column from one downwards.

Removing $h$ quadratics leaves a profile of length $l_0=l-h$,
size $w_0=u-i+l-2h$. Raise each remaining degree by the rule
\[
 2\mapsto p_*+1,\qquad p\mapsto p+1\ (3\le p<p_*),\qquad
 p\mapsto p+2\ (p\ge p_*) .
\]
The new degrees are distinct for distinct inputs. Denote the total
increase by $J$ and put $N=w_0+J-2l_0$. At most $A$ degrees are
at least $p_*$. With $B=\sum_{p\ge4}(p-3)m_p$ we have
\begin{equation}\label{md:sizes}
\begin{aligned}
 l_0&\le u-l+A,& J&\le l_0+2A,& N&\le u+2A,\\
 w_0&\le3u/2+2A,&
 w_0+J&\le 2u-2i-2m_2-B+4A .
\end{aligned}
\end{equation}
Indeed $u-l=i+\sum_{p\ge3}(p-2)m_p$, and for $p\ge3$ use
$p\le3(p-1)/2$ and $p+1=2(p-1)-(p-3)$.

\topic{A long row of the cubic factor}
We need each remaining constituent $s_\rho$ to satisfy
\begin{equation}\label{md:room}
                         \rho_1+J\le a-A.
\end{equation}
Put $z=(w_0+J-a+A)_+$. For the summands $s_\delta$ of
$h_{m_3}[h_3]$ with $k=3m_3-\delta_1\ge z$ this follows from
$\rho_1\le w_0-k$, and we set $e=0$.
For $k<z$ put $e=\lfloor m_3/3\rfloor$. Then
\[
 2i+2m_2+B\le2u-a+5A-z,\qquad
 2m_3\ge u-i-m_2-3B\ge3a-5u-15A+3z,
\]
so $k\le m_3-e$ and $4e\ge z$. Shortening $\delta_1$ by $3e$
preserves its multiplicity in passing to $h_{m_3-e}[h_3]$.
Indeed the shortened part is at least $2k$, and in the first-letter
Weyl extraction at transverse degree $k$ at most $k$ cubic slots
are occupied. Explicitly, with the first letter specialized to
one, $h_m[1+Y]=\sum_{i=0}^m h_i[Y]$ for
$Y=h_1[W]+h_2[W]+h_3[W]$. Only $i\le k$ can contribute, even
after multiplying by the transverse Weyl factors. Pure first letters fill the others in either case.
By Pieri the second group is therefore bounded by
$h_{3e} h_{m_3-e}[h_3]$. Keep $h_{3e}$ with $s_{2\gamma}$.
Subtract $e,3e,e,2e$ from $l_0,w_0,J,N$ respectively.
Now \eqref{md:sizes} still holds and $w_0+J$ has dropped by $4e$,
giving \eqref{md:room} for this group too.

Add $M$ more degrees at least four and fill to $j$ slots with
quadratics. We will choose the extra degrees so the total excess
is $K$. The maximum number $m$ of nonquadratic slots over all
choices satisfies $m\le u-d+3A$. If $d\le a-u-12A$ then
$m+2d\le j$ and $K+d-1\le j$. Otherwise
\[
 j-d-\lceil j/4\rceil-4m\ge 3a/4-4u+3d-15A-2
                  \ge15a/4-7u-51A-2>0 .
\]
Thus Lemma~\ref{md:planes} applies to all profiles together.
This last inequality accounts for the constant $15/28$.

\topic{Transferring the tableaux}
Take a constituent $\xi$ in $s_{2\gamma}h_{3e}h_a h_{a+i}h_{b-2-l}$.
Its first three parts $x,y,z_3$ satisfy
\[
 x\ge X=\max(a,b-2-l),\quad x+y\ge a+X,\quad
 x+y+z_3\ge2a+b-2+i-l
\]
by multiplying the largest row factors first. Each remaining
constituent $\rho$ occurs with at least its old multiplicity as
$\rho^+=\rho+(J)$ in the raised profile. Multiplication by first
letters in each slot preserves the highest equations, and no two
distinct degrees have merged.

From a Littlewood--Richardson tableau of $\beta/\xi$ with content
$\rho$ construct one of $\beta/\sigma$ with content $\rho^+$.
Write $x',y'$ for the first two parts of $\sigma$. Suppose first
$y\ge Q$. If row $i$ contains $n_i$ ones, we may shorten $\xi_i$
down to $\xi_{i+1}+n_{i+1}$, adding ones. No old one has a skew cell
above it. Thus these changes form a horizontal strip and preserve
both column strictness and the lattice word. Requiring in addition
$x'\ge X$, $y'\ge Q$, the total available shortening is at least
\[
 \min(x,x+y-X,x+z_3-Q,x+y+z_3-X-Q)-\rho_1 .
\]
This follows by summing the row gaps with either or both extra
constraints active. The first two entries are at least $a$ and
the last two are at least $(3a-1-l)/2-Q$ and $2a-2-l-Q$,
respectively, both larger than $a$. By \eqref{md:room} we can
shorten by $J$ in a fixed row order.

If $y<Q$, row two contains at least $Q-y$ ones. Otherwise its other
entries being twos, we would have
$\beta_2<Q+w_0/2\le3u/4+6A+1<a-u-2$.
Move the leftmost $Q-y$ ones up and insert $J$ further ones in
row one. Indeed $y'=Q$ and
\[
 x'=x+y-J-Q\ge a+X-J-Q\ge\max(X,\beta_2),
\]
since $\beta_2\le Q+w_0$ and $J+2Q+w_0\le5u/2+15A+2<2a$.
The new cells lie above no lower cells. Moving ones earlier preserves
the lattice word. In both cases the construction is injective for
fixed $\xi,\sigma$, since the changed entries are known, and
\[
 x'+y'\ge a+b-2-l-J\ge b+r+\Omega_c(a).
\]

Put $p=\min(x',b-1)$ and $q=b+r-p$. We have
$r+1\le q\le r+2+l<a$, $q\le g+r$. Hence $\theta=(p,q)$ occurs in
$D_j=h_a h_{g+r}-h_b h_r$ by Pieri. It fits inside $\sigma$ by
the preceding inequality if $p=x'$, and by $y'\ge Q$ otherwise.
Number each column of $\sigma/\theta$ from one downwards, giving
a Littlewood--Richardson tableau of content $\eta$. Indeed the
removed heights weakly decrease across the columns and each entry
above one has a distinct predecessor earlier in the word. We obtain
\[
 \begin{aligned}
 |\eta|&=2(j-l_0)+K-N\le2a+u,\\
 \eta_1+\eta_2+\eta_3&\ge2a-2+i-l-J-r\ge2a-2-u-7A .
 \end{aligned}
\]
The first equality subtracts $|\theta|$ from
$|\sigma|=2a+b-2+i-l+2h+3e-J$. For the second line count the
cells in the first three rows of $\sigma/\theta$.

\topic{Filling the remaining slots}
If $b_t$ and $e_t$ are the column heights of $2\gamma$ and $\eta$,
then $b_t-3\le e_t\le b_t+5$. Indeed we added four horizontal strips,
changed each height by at most one, removed at most two cells per
column and sorted. The bounds survive sorting. Since
$b_{2i-1}=b_{2i}$, the multiplicity $e_{2i-1}-e_{2i}$ of each odd
part $2i-1$ is at most eight. Their total number is $O(\log a)$, as the total drop within
each constant block of the $b_t$ is at most eight.

Put $L=K-N+2M$, so $2A+2M\le L\le u+4A+2M$.
Remove $L$ cells from $\eta$ to leave an even diagram $2\alpha$
of size $2(j-l_0-M)$. First round every part down to an even number,
then remove pairs from the first twenty rows, starting at row twenty,
down to the rounded level of row twenty-one as necessary. The remaining
count is even, and there is room since
\[
             2a-5-u-7A-3(2a+u)/21>L .
\]
Rounding removes at most eight boxes per column, and the
next step removes at most twenty more. Each removed column
therefore has height at most $28$. Thus for \emph{any}
distinct additional degrees $F_1,\ldots,F_M$ summing to $L$ and
at most $L/28$,
\[
           [s_\sigma]D_j H_{j-l_0-M}'\prod_{\nu=1}^M h_{F_\nu}\ge1 .
\]
Indeed numbering columns of $\eta/2\alpha$ gives content with
at most $28$ parts, dominating the sorted $F_\nu$ by averaging.
Apply Young's rule \cite{Fulton}, the even-diagram identity and
$c_{\theta,\eta}^{\sigma}>0$.

\topic{Counting the copies}
For fixed $i,\pi,\gamma$ and group, there are at most
$\exp(O(\log^2 a))$ paths of horizontal strips to $\xi$.
Only the first row and rows with a positive preceding gap can grow.
Their number at most doubles plus one per step. Append $b-2-l$
last, so all lower increments are $O(a)$ and the first is determined.
For each path and fixed $\rho$, the injection bounds the number of
tableaux by $\sum_\sigma c_{\sigma,\rho^+}^{\beta}$. The shape $\sigma$ recovers the added cells and their entries
for this path. Distinct $\sigma$ give separate contributions,
and $\rho\mapsto\rho^+$ is injective within the group.
All these $\sigma$
occur together for any given choice of the $F_\nu$, and all
$\rho^+$ occur together with their multiplicities. Thus the path
count suffices without an extra factor for contents or tableaux.

Choose $F_i$ for $i<M$ within $L/(100M^3)$ of
\[
                L/M+(i-(M+1)/2)L/(10M^2)
\]
and determine $F_M$ by the sum. The last error is at most
$L/(100M^2)$, so these are strictly increasing in
$[0.9L/M,1.1L/M]$. Avoid the $O(M)$ values in this interval already
used by the raised profile, whose total size is $O(a)$. The last free
choice avoids forbidden values for both remaining degrees. Thus
$\Omega_c(a/M^3)$ choices per free degree give at least
$\exp((1-o(1))M\log a)$ profiles.

Conversely, from an output profile of total size $O(a)$ we can
identify the additional degrees in at most $(O(M))^M$ ways by their
lower bound. Remove these and the quadratics and invert the degree
rule. Guessing $e,h$ in at most $(a+1)^2$ ways recovers $\pi$ and $i$.
The choice of $\gamma$ costs at most $\exp(O(\log^2 a))$.
Let $P$ bound the paths per group, $U$ the uses per profile
and $R$ the number of available profiles per group from below.
A group $G$ fixes $i,\pi,\gamma$ and the cubic case.
Let $A_G$ be its contribution after the Schur upper bounds
on \eqref{md:major} at $\beta$. Repeated coverage is harmless,
since we need only an upper bound on the sum. Write $B_F$ for the
multiplicity supplied at $\beta$ by the output profile $F$.
Each of the $R$ choices supplies every individual path, so
$A_G\le P B_F$ for each such $F$. Summing first over these
choices and then over the groups gives
\[
 \sum_G A_G\le \frac{PU}{R}\sum_F B_F
       \le \sum_F B_F\le [s_\beta]D_j C_{s,j}.
\]
Indeed $\log(PU)=O_c(\log^2 a+M\log M)=o(M\log a)$,
and the last inequality is Lemma~\ref{md:planes}.
\end{proof}

\subsection{The first two corrections at finite degrees}
The argument with many choices of degrees gives no small threshold.
At the first correction a direct calculation suffices.

\begin{proposition}\label{md:second}
If $5\le a<b$, $t+\beta_1\le(a-1)(b-1)$ and $t=2a+b-2$,
then $v(b,a)\ge v(a,b)$.
\end{proposition}
\begin{proof}
Only $E_a h_{b-2}$ is lost, where
$E_a=e_2[h_a]=\sum_{l\le a,\ l\ \mathrm{odd}}s_{(2a-l,l)}$
by the symmetric square rule. For a contributing $l$ take
$\eta=(2a-l-1,l-1)$ in $C_{a-1,a-1}=h_{a-1}[h_2]$.
The horizontal strip $\beta/(2a-l,l)$ gains two cells in
$\beta/\eta$, one in each of the first two rows. Consecutive rows
overlap in at most one column. Except for a triple overlap, put
twos in the bottom cells of doubled columns and ones elsewhere.
With no overlap put a single two at the right of row two.
This is a lattice tableau. Indeed each two is rightmost, and with
two overlaps the middle row has at least two cells. Two overlaps
force $\beta_2=2a-l,\ \beta_3=l$ and hence $b-2=\beta_1\ge a$.
Thus the content occurs in
$D_{a-1}=\sum_{i=1}^{\min(a,g)}s_{(b-i,i)}$.
Distinct labels $l$ use distinct $\eta$.

A triple overlap forces $l=a$ odd, $\beta=(b-2,a,a)$ and $g\ge2$.
Only this label contributes. If $g\ge3$, taking $\eta=(a+1,a-3)$
gives three doubled columns between rows two and three, with
content $(b-3,3)$. If $g=2$, use $s_{(a,3)}$ in $D_{a-2}$ and
its complement $s_{(a,a-3)}$ in the rectangle $(a,a,a)$.
The latter occurs in $C_{a-1,a-2}=h_3 h_{a-3}[h_2]-h_1 h_{a-2}[h_2]$.
Indeed the first term uses the two even pairs $(a-3,a-3)$ and
$(a-1,a-5)$, the second only $(a-1,a-3)$.
\end{proof}

\begin{remark}[Preliminary finite extension]\label{md:finite}
The proposed bound at $a\ge7$ is $t\le2a+b-1$ for every $b>a$.
Here $2t\le(a-1)(b-1)$, so only $u=1$ remains. We give the
precise coefficient test for which the finite case analysis still
needs verification. Write $H_v'=h_v[h_2]$ and $E_v=e_2[h_v]$.
In at most four variables it suffices to show
\[
\begin{aligned}
 &D_a H_a'+ D_{a-1}(h_3 H_{a-2}'-h_1 H_{a-1}')\\
 &\quad +D_{a-2}\big((s_{(6)}+s_{(4,2)})H_{a-4}'
                  -s_{(3,1)}H_{a-3}'+e_2 H_{a-2}'\big)\\
 &\qquad\succeq h_a h_{a+1}h_{b-2}+E_a s_{(b-3,2)}
                  -\mathbf1_{g=1} E_{a+1} h_{a-2}.
\end{aligned}
\]
Indeed the left side retains $j=a,a-1,a-2$ of \eqref{md:marked},
expanding lists at excess zero, one and two. The right side is
\eqref{md:loss}, since $O_{b-2,1}=h_2h_{b-3}-h_1h_{b-2}$.
Longer shapes follow from Proposition~\ref{md:first}. For $g\ge2$,
$D_a H_a'=h_a h_{g-1} H_a'\succeq h_{b-2} h_1 H_a'
\succeq h_{b-2}h_a h_{a+1}$ by Pieri, since each pair of size
$2a+1$ becomes even on removing its odd row's last cell. At $g=1$
the missing factor $h_1$ makes the reverse correction necessary.
Proposed result~\ref{md:interval} uses none of these finite checks.
\end{remark}

\section{Concluding remarks}
\topic{Two deletions} At width $a+1$ the degree bound costs deletion at most one dimension.
At the next width the choice of target space already matters.
Let $\beta_1=a+2$, $\ell(\beta)\le a-1$ and $|\beta|\le a^2$. In $M_a(\beta)$ let $\mathcal D$
consist of the restrictions to centered slots of symmetric highest
polynomials of type $\beta$ on $a$ independent slots, of degree at most
$a$ in each. We impose no translation invariance before restriction.
Setting two slots to zero maps $M_{a+2,a}(\beta)$ into $\mathcal D$.
Is this map onto? The question asks which restrictions extend with both
symmetry and translation invariance after adding two slots.
Writing $R_2$ for the map, surjectivity would reduce the comparison
to $\dim\ker R_2\ge\operatorname{codim}_{M_a(\beta)}\mathcal D$.

To see the distinction, let $a\ge6$ be even and
$\beta=((a+2)^{a-2},4)$. Complementing on $H_a$ gives
\[
 \dim M_a(\beta)=\dim(\Sym^{a-2}H_a)^{\mathfrak S_a},
\]
the number of partitions of $a-2$ into parts at least two, since the
symmetric functions on centered scalars form a polynomial ring on the
elementary functions of degrees $2,\ldots,a$. The partitions
$(a-2)$ and $(a-4,2)$ are distinct, so this dimension is at least two. Yet $\dim \mathcal D\le1$.
Indeed $|\beta|=a^2$, so every representative as above must have
degree $a$ in every slot. Complementing on $\C^a$ gives the bound
$[s_{(a+2,a-2)}]h_a[h_2]=1$ by the even-row identity \cite{Mac}.
Both determinant twists have even exponent.

\topic{A single complete column} For $\mathcal T$, the question at the end of \cite{Lift} remains
particularly natural. Is $\mathcal T$ injective on every component with
$b=a+1$ and $\lambda_a=1$? Together with Theorem~\ref{thm:col} this
would settle the comparison at full height for adjacent degrees.
For $a\ge3$, $\lambda_2\le a$ and $\lambda_{a-1}\ge3$,
the case $\lambda_a=1$ follows from the criterion proposed
in \cite[Theorem~1]{Sparse}, applied to the last two rows.
In Proposition~\ref{prop:rank} the fifth row is empty. A single
determinant in Section~\ref{sec:columns} leaves an alternating polynomial
in place of the symmetric one. In Lemma~\ref{lem:col-pairings} the factor $A_j^2$ removes a
transposition from the coefficient extraction. With a single
determinant the factor is only $A_j$, so this argument fails.

\section*{AI statement}
AI models assisted with proofs, computation, writing and review
(OpenAI GPT-6.3 Astra in Codex, Anthropic Claude Fable 5.2,
and Google Gemini Carbon).
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\appendix
\section{An explicit kernel vector and a minor}\label{app:rank}

We give the calculations for Table~\ref{tab:five}. The file
\texttt{witness.py} \cite{Checks} uses integer arithmetic and the Python standard library.
For $d=\ell(\lambda)$ and $\rho=(d-1,\ldots,0)$, multiply by the Weyl
denominator to obtain
\[
 [s_\lambda]h_n[h_m]=
 [z^nx^{\lambda+\rho}]\,
 \det(x_i^{d-j})_{i,j=1}^d
 \prod_{\nu\in\mathbb N_0^d,\ |\nu|=m}(1-zx^\nu)^{-1}.
\]
The logarithmic derivative in $z$ gives a short recursion. If
$w_r(\mu)$ denotes the coefficient of $z^r x^\mu$ in the product alone,
then $w_0(\mu)=\mathbf1_{\mu=0}$ and
$r w_r(\mu)=\sum_{j=1}^r\sum_{|\nu|=m} w_{r-j}(\mu-j\nu)$,
with negative indices giving zero.
This gives the displayed multiplicities at $(n,m)=(5,6),(6,5)$.
The ranks in the first four rows follow from Theorem~\ref{thm:rank} and
Theorem~\ref{thm:col}.

For the last rank use the notation of Proposition~\ref{prop:rank}.
Index a monomial by its list of exponent triples, writing $ijk$ for
$(i,j,k)$. In the basis of orbit \emph{averages}, collect equal
unordered lists by adding their coefficients. To apply $\mathcal T$,
choose a positive entry in each triple and subtract one there. Record
the counts of chosen positions in a sixth triple, multiply by the
product of the five entries before subtraction, and collect again.
Indeed the product of transfers commutes with permutations of the old
slots, and the final average sends every ordering of a list to the
same basis vector.

There are $1527$ unordered lists of six triples of degree five
with sum $(12,12,6)$, by the product formula above before multiplication
by the determinant. Expanding the minors by permutations gives coefficient
$105792$ in $U$ at $(600,600,060,060,006)$ and zero at all $1527$ lists
in $\mathcal TU$. For $\mathcal TF_1,\ldots,\mathcal TF_4$ the following
rows, divided by the factors in the middle column, give a nonzero minor.
\[
\begin{array}{c@{\qquad}r@{\qquad}rrrr}
(050,050,401,401,302,122)&960&0&0&-12&0\\
(050,401,311,131,131,302)&13824&0&6&0&-1\\
(320,050,311,311,221,113)&768&0&-114&0&117\\
(500,230,050,311,131,104)&192&-450&32&114&-43
\end{array}
\]
The scaled determinant is $3175200$. Thus the rank is at least four.
Since $S=5$ and $U$ is a nonzero kernel vector, the rank is exactly four.

\end{document}